\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=30mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,hyperfootnotes=false]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\AGL}{AGL}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Stab}{Stab}
\newcommand{\F}{\mathbb F}
\newcommand{\one}{\mathbf 1}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\fr}{\mathrm{fr}}
\newcommand{\Ga}{\mathbf G_a}
\newcommand{\Gm}{\mathbf G_m}
\newcommand{\Ru}{R_{\mathrm u}}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\renewcommand{\thepart}{\arabic{part}}
\renewcommand{\theHsection}{\thepart.\arabic{section}}
\makeatletter
\let\KacAddContentsLine\addcontentsline
\let\KacBibliography\thebibliography
\let\KacLabel\label
\let\KacRef\ref
\let\KacCite\cite
\let\KacBibitem\bibitem
\newcommand{\KacLocalContents}[1]{%
  \setcounter{section}{0}%
  \setcounter{equation}{0}%
  \setcounter{theorem}{0}%
  \section*{Contents}%
  \@starttoc{#1}%
  \renewcommand{\addcontentsline}[3]{%
    \def\KacTarget{##1}\def\KacMainToc{toc}%
    \ifx\KacTarget\KacMainToc
      \KacAddContentsLine{#1}{##2}{##3}%
    \else
      \KacAddContentsLine{##1}{##2}{##3}%
    \fi}%
  \renewcommand{\thebibliography}[1]{%
    \KacBibliography{##1}%
    \addcontentsline{toc}{section}{\refname}}%
}
\newcommand{\KacRenumberMainLabel}[1]{%
  \def\KacKey{#1}\def\KacMainKey{thm:main}%
  \ifx\KacKey\KacMainKey
    \KacLabel{kac6:thm:main}%
  \else
    \KacLabel{#1}%
  \fi}
\newcommand{\KacRenumberMainRef}[1]{%
  \def\KacKey{#1}\def\KacMainKey{thm:main}%
  \ifx\KacKey\KacMainKey
    \KacRef{kac6:thm:main}%
  \else
    \KacRef{#1}%
  \fi}
\NewDocumentCommand{\KacSevenCite}{o m}{%
  \let\KacKeys\@empty
  \@for\KacKey:=#2\do{%
    \ifx\KacKeys\@empty
      \edef\KacKeys{kac7:\KacKey}%
    \else
      \edef\KacKeys{\KacKeys,kac7:\KacKey}%
    \fi}%
  \IfNoValueTF{#1}
    {\edef\KacCall{\noexpand\KacCite{\KacKeys}}}
    {\edef\KacCall{\noexpand\KacCite[\unexpanded{#1}]{\KacKeys}}}%
  \KacCall}
\NewDocumentCommand{\KacSevenBibitem}{o m}{%
  \IfNoValueTF{#1}{\KacBibitem{kac7:#2}}{\KacBibitem[#1]{kac7:#2}}}
\makeatother

\title{Counterexamples to three conjectures of Kac}
\author{Qiyue Tang}
\date{30 November 2026}
\hypersetup{pdftitle={Counterexamples to three conjectures of Kac},pdfauthor={Qiyue Tang}}

\begin{document}
\maketitle
\begin{abstract}
We disprove the rational-orbit assertion of Kac's Conjecture~6 (1983),
the orbit-number assertion of Kac's Conjecture~7 (1983),
and Kac's Conjecture~8 (1983).
\end{abstract}
\begingroup
\renewcommand{\thefootnote}{}%
\footnotetext{\textbf{Mathematics Subject Classification (2020).}
Primary 14L30, 20G40. Secondary 14L24, 20G05, 20C20, 20B30, 11T06.
\par\textbf{Keywords.} Kac conjectures, dual representations, orbit counts,
stabilizers, unipotent radical, alternating groups.}%
\endgroup
\tableofcontents

\clearpage\part{Kac's Conjecture 6}
\begingroup\KacLocalContents{kacsix}
\let\label\KacRenumberMainLabel
\let\ref\KacRenumberMainRef
\section{Introduction}

Let \(G\) be a linear algebraic group over a field \(k\), acting on a
finite-dimensional \(k\)-vector space \(M\). The dual representation
\(M^*=\Hom_k(M,k)\) has action
\[
 (g\lambda)(m)=\lambda(g^{-1}m).
\]
For \(m\in M(k)\), let \(G_m\) denote its full algebraic stabilizer.
An algebraic group is unipotent if, over an algebraic closure of \(k\),
it admits a faithful representation by upper unitriangular matrices.
Put
\[
 M_0(k)=\{m\in M(k):G_m\text{ is unipotent}\}.
\]
The quotient \(M_0(k)/G(k)\) denotes the set of orbits of the rational
points under \(G(k)\).

In his 1980 work on representations of graphs, Kac recalled equality
of the total orbit counts for a representation over a finite field
and its dual, a special case of a result of Brauer
\cite[Lemma~2.10]{Kac1980}. He also compared the counts
after fixing the conjugacy class of a maximal split torus of the
stabilizer \cite[Lemma~2.11]{Kac1980}. A point was called
quasifree when its stabilizer contained no nontrivial split torus
\cite[\S2.2]{Kac1980}. Kac then conjectured, over an algebraically
closed field of characteristic zero, equality of both the
cardinalities and the maximal dimensions of families of quasifree
orbits for a representation and its dual
\cite[\S2.5, Conjecture~(*)]{Kac1980}.

In his Montecatini lectures, delivered in 1982 and published in 1983,
Kac formulated the following assertion about full unipotent
stabilizers as the orbit-count part of Conjecture~6
\cite[\S1.16]{Kac1983}: if
\[
 \operatorname{char}k=0
 \quad\text{or}\quad
 \operatorname{char}k>\dim M,
\]
then
\begin{equation}\label{eq:kac}
 \#\bigl(M_0(k)/G(k)\bigr)
 =
 \#\bigl((M^*)_0(k)/G(k)\bigr).
\end{equation}
The conjecture also proposes equality of the maximal dimensions of
families of such orbits. Its group variable ranges over linear
algebraic groups, including finite constant groups. We give explicit
finite-field representations for which \eqref{eq:kac} fails.

The total-orbit equality has a short proof by fixed-point counting;
it is also discussed in \cite[p.~326]{Isaacs2001}.
If a finite group \(H\) acts on a space \(M\) over \(\F_q\)
and \(A\) is the matrix of \(h\in H\), its dual matrix is
\((A^{-1})^{\mathsf t}\). The identity
\[
 A^{-1}-I=-A^{-1}(A-I)
\]
implies
\[
 \rank(A-I)=\rank\bigl((A^{-1})^{\mathsf t}-I\bigr).
\]
The two fixed spaces therefore have the same dimension, and hence
the same number of points. For each orbit, the sum of the stabilizer
orders of its points is \(|H|\), by the orbit--stabilizer formula.
Counting pairs \((h,m)\) with \(hm=m\) therefore gives
\[
 \#\bigl(M(\F_q)/H\bigr)
 =\frac1{|H|}\sum_{h\in H}q^{\dim M^h}
 =\frac1{|H|}\sum_{h\in H}q^{\dim(M^*)^h}
 =\#\bigl(M^*(\F_q)/H\bigr),
\]
where \(M^h\) is the fixed subspace of \(h\).
Restricting the count to prescribed stabilizers gives a different
question.

Isaacs \cite[pp.~325--326]{Isaacs2001} considered the alternating group
\(A_5\) acting on the subspace of \(\F_5^5\) whose coordinate sum is
zero, and recorded the
orbit sizes on this module and on its group of linear characters.
For the additive group of a vector space over \(\F_5\), the map
\[
 \lambda\longmapsto
 \bigl(v\longmapsto \exp(2\pi i\lambda(v)/5)\bigr)
\]
uses any integer representative of \(\lambda(v)\in\F_5\) in the
exponent; changing the representative by a multiple of \(5\) leaves
the value unchanged. Every additive character takes values in the
fifth roots of unity, so its exponents define a unique
\(\F_5\)-linear form. The dual action makes this identification
equivariant.
Thus the smallest example below is Isaacs's example. The two orbit
lists there have their module labels interchanged: the subspace
defined by the coordinate sum has five fixed vectors. We verify the
fixed-vector counts in Section~\ref{sec:prime}.
Isaacs's subsequent results compare orbit sizes with respect to
auxiliary primes that do not divide the order of the group acted
upon \cite[Theorems~A and~B]{Isaacs2001}.

Fawcett, O'Brien and Saxl
\cite[\S4.3, Proposition~4.11]{FOS2016} use repeated coordinates
and translations of the coordinate set to study regular orbits on
the fully deleted permutation module. In characteristic \(p\),
for \(A_p\), this module is the quotient of the augmentation module
by its constant line and has dimension \(p-2\).
The two modules compared here both have dimension \(p-1\).
Our count over extension fields also uses
zero-sum subsets of finite fields. The identities needed for those
subsets are special cases of Li and Wan's formulas
\cite[Theorem~1.2]{LiWan2008}; we give their elementary proofs in
Section~\ref{sec:subsets}.

The following theorem extends Isaacs's example to every prime
\(p\geq5\) and every finite extension of \(\F_p\), computing both
sides of \eqref{eq:kac}.

\begin{theorem}\label{thm:main}
Let \(p\geq5\) be prime and \(f\) a positive integer. Put
\(q=p^f\) and \(k=\F_q\).
Let \(A_p\) be the alternating group on \(p\) letters.
The constant algebraic group \(G=A_p\) acts by
permuting coordinates on
\[
 V=\left\{(x_1,\ldots,x_p)\in k^p:
                 \sum_{i=1}^p x_i=0\right\}.
\]
This representation is faithful and has dimension \(p-1\).
Its orbits with full unipotent stabilizer satisfy
\begin{align}
 \#\bigl(V_0(k)/G\bigr)
 &=
 \frac2q\binom qp+\binom{q-1}{p-2}
       -\frac{(p-2)(q-1)}p,\label{eq:primal-main}\\
 \#\bigl((V^*)_0(k)/G\bigr)
 &=
 \frac2q\binom qp+\binom{q-1}{p-2}
       +\frac{2(q-1)}p.\label{eq:dual-main}
\end{align}
Consequently,
\begin{equation}\label{eq:gap-main}
 \#\bigl((V^*)_0(k)/G\bigr)
 -
 \#\bigl(V_0(k)/G\bigr)=q-1.
\end{equation}
Every unipotent stabilizer on \(V\) is trivial.
On \(V^*\), the nontrivial unipotent stabilizers are cyclic of order
\(p\), and they occur in exactly \(2(q-1)/(p-1)\) orbits.
\end{theorem}

Here \(G(k)=A_p\), so the same symbol \(G\) is used in the orbit
quotients. All expressions involving binomial coefficients and
division are ordinary rational-number expressions for integer counts.

\begin{corollary}\label{cor:kac}
The assertion about rational orbits in Kac's Conjecture~6 is false.
For every prime \(p\geq5\), the above representation over \(\F_p\)
satisfies
\[
 \dim V=p-1<p,\qquad
 \#\bigl(V_0(\F_p)/A_p\bigr)=2,\qquad
 \#\bigl((V^*)_0(\F_p)/A_p\bigr)=p+1.
\]
\end{corollary}

\begin{proof}
Put \(q=p\) in \eqref{eq:primal-main} and \eqref{eq:dual-main}.
The characteristic condition holds because \(\dim V=p-1\),
and \(2\neq p+1\).
\end{proof}

\section{The representation and its stabilizers}\label{sec:stabilizers}

Fix \(p,q,k,G\) as in Theorem~\ref{thm:main}. Write
\[
 W=k^p,\qquad \one=(1,\ldots,1),\qquad L=k\one.
\]
We use the action
\((\sigma x)_i=x_{\sigma^{-1}(i)}\).
The vector space quotient \(W/L\) will be written using classes
\([x]=x+L\).

\begin{lemma}\label{lem:dual}
The coordinate pairing induces a \(G\)-equivariant isomorphism
\[
 W/L\xrightarrow{\ \sim\ }V^*,\qquad
 [y]\longmapsto\left(v\longmapsto\sum_{i=1}^p y_i v_i\right).
\]
The actions on \(V\) and \(V^*\) are faithful. At a \(k\)-rational
point of either space, the algebraic stabilizer is the constant
group given by its stabilizing permutations.
\end{lemma}

\begin{proof}
Let \(e_1,\ldots,e_p\) be the standard basis of \(W\).
Every \(v\in V\) has the expression
\[
 v=\sum_{i=1}^{p-1}v_i(e_i-e_p).
\]
The vectors \(e_i-e_p\), \(1\leq i<p\), are linearly independent,
as seen from their first \(p-1\) coordinates. They therefore
form a basis of \(V\), and \(\dim V=p-1\).
A vector \(y\) annihilates \(V\) under the pairing precisely when
it annihilates every \(e_i-e_j\). These equations give
\(y_i=y_j\) for all \(i,j\), so the annihilator is \(L\).
Conversely, a constant vector annihilates \(V\) by its defining
equation. The induced map \(W/L\to V^*\) is injective, and both
spaces have dimension \(p-1\), so it is an isomorphism.
Equivariance follows from
\[
 \sum_i(\sigma y)_i v_i=\sum_i y_i(\sigma^{-1}v)_i.
\]

Suppose that a permutation \(\sigma\) fixes every vector in \(V\).
Then it fixes every \(e_i-e_j\). Since \(1\neq-1\) in \(k\), the
positions of the two nonzero coefficients imply
\(\sigma(i)=i\) and \(\sigma(j)=j\). Thus \(\sigma=1\).
The dual of a faithful representation is faithful as well, since
its matrices are the inverse transposes of the original matrices.

The constant group \(G\) is a disjoint union of copies of
\(\operatorname{Spec}k\), one for each permutation.
For a rational point, the stabilizer equations on any such copy
either vanish identically or give the empty subscheme.
Its stabilizer is therefore a constant finite reduced subgroup.
Extending the ground field creates no further stabilizing
permutations. This also applies on \(W/L\), since every rational
class has a representative in \(W(k)\).
\end{proof}

A unipotent matrix \(I+N\) in characteristic \(p\) has order a power
of \(p\): choose \(a\) with \(N^{p^a}=0\), and use
\((I+N)^{p^a}=I\).
In particular, a nonidentity matrix of order \(2\) or \(3\) is not
unipotent here. Conversely, if \(g^p=I\), then
\((g-I)^p=0\). A basis adapted to the nilpotent matrix \(g-I\)
puts every power of \(g\) in upper unitriangular form.
Hence a cyclic subgroup of order \(p\) is unipotent.
These observations suffice for all the stabilizers below.

\begin{lemma}\label{lem:tuples}
Let \(x=(x_1,\ldots,x_p)\in W(k)\). Its stabilizer in \(A_p\) is
unipotent exactly in the following two cases:
\begin{enumerate}
 \item all \(p\) coordinate values are distinct;
 \item one value occurs twice and the remaining \(p-2\) values
       occur once each and differ from the repeated value.
\end{enumerate}
In either case the stabilizer is trivial.
The orderings of a fixed multiset give two \(A_p\)-orbits in
case~{\rm(1)} and one \(A_p\)-orbit in case~{\rm(2)}.
\end{lemma}

\begin{proof}
For \(a\in k\), put \(m_a=\#\{i:x_i=a\}\).
The stabilizer of \(x\) in the symmetric group \(S_p\) is
\(\prod_{a\in k}S_{m_a}\), acting on the sets of equal coordinates.
If some \(m_a\geq3\), the stabilizer in \(A_p\) contains a
\(3\)-cycle. If \(m_a,m_b\geq2\) for distinct \(a,b\in k\),
it contains a double transposition. These give nonidentity
elements of orders \(3\) and \(2\), respectively, and hence
exclude unipotence.

Every remaining multiplicity pattern is one of the two listed.
In case~(1) the \(S_p\)-stabilizer is trivial. In case~(2) it
consists of the identity and the transposition interchanging the
two equal positions. That transposition is odd, so its intersection
with \(A_p\) is trivial.
There are \(p!\) distinct orderings in case~(1) and \(p!/2\) in
case~(2). Each \(A_p\)-orbit has size \(|A_p|=p!/2\), which gives
the asserted orbit counts.
\end{proof}

\begin{lemma}\label{lem:quotient}
A class \([x]\in W(k)/L(k)\) has unipotent stabilizer exactly when
its coordinate multiset is of one of the two types in
Lemma~\ref{lem:tuples}. In case~{\rm(2)} its stabilizer is trivial.
In case~{\rm(1)}, with coordinate set \(S\subset k\), its
stabilizer is nontrivial exactly when
\[
 S=a+\F_p c\qquad(a\in k,\ c\in k^\times).
\]
In this event the stabilizer is cyclic of order \(p\); otherwise
it is trivial.
\end{lemma}

\begin{proof}
A permutation \(\sigma\in G\) stabilizes \([x]\) precisely when
\begin{equation}\label{eq:translation}
 \sigma x=x+c_\sigma\one
\end{equation}
for a uniquely determined \(c_\sigma\in k\).
Since every permutation fixes \(\one\),
\[
 (\sigma\tau)x=\sigma(x+c_\tau\one)
              =x+(c_\sigma+c_\tau)\one.
\]
Thus \(c_{\sigma\tau}=c_\sigma+c_\tau\), giving a homomorphism
\[
 G_{[x]}\longrightarrow(k,+),\qquad
 \sigma\longmapsto c_\sigma,
\]
whose kernel is \(G_x\).
In each of the other multiplicity patterns,
\(G_{[x]}\) contains the element of order \(2\) or \(3\) exhibited
in Lemma~\ref{lem:tuples}, so it is not unipotent.

In case~(2), a translation preserving the coordinate multiset
must preserve its unique repeated value. Thus \(c_\sigma=0\)
in \eqref{eq:translation}, and the quotient stabilizer equals
the trivial group \(G_x\).

In case~(1), define the additive subgroup
\[
 H_S=\{c\in k:S+c=S\}.
\]
Its action by translation on \(S\) is free: a nonzero translation
fixes no element of \(k\). All its orbits on \(S\) consequently
have size \(|H_S|\), so \(|H_S|\) divides \(|S|=p\).
If \(H_S\neq0\), then \(H_S=\F_p c\) for any nonzero
\(c\in H_S\), and \(S\) is a single coset of this subgroup.

Conversely, each \(c\in H_S\) determines a unique permutation
carrying the ordered tuple \(x\) to \(x+c\one\).
For \(c\neq0\), iteration gives \(\sigma^j x=x+jc\one\).
Since the coordinates are distinct, their permutation stabilizer
in \(S_p\) is trivial. Thus \(\sigma^p=1\), while
\(\sigma^j\neq1\) for \(1\leq j<p\).
A permutation of \(p\) letters of order \(p\) is a \(p\)-cycle,
which is even because \(p\) is odd.
Thus every element of \(H_S\) is attained by a permutation in
\(A_p\), and the homomorphism above identifies \(G_{[x]}\)
with \(H_S\). The resulting stabilizers are trivial or cyclic
of order \(p\), and hence unipotent.
\end{proof}

\section{Zero-sum subsets}\label{sec:subsets}

For a finite subset \(D\subset k\) and a nonnegative integer \(r\),
write
\[
 N_r(D)=\#\left\{S\subset D:|S|=r,\ \sum_{s\in S}s=0\right\}.
\]
The empty sum is zero, so \(N_0(D)=1\).
The next two identities are special cases of
\cite[Theorem~1.2]{LiWan2008}. We include the counting arguments.

\begin{lemma}\label{lem:subsets}
For \(0\leq r<p\),
\begin{equation}\label{eq:nonzero-subsets}
 N_r(k^\times)
 =\frac1q\left(\binom{q-1}{r}+(-1)^r(q-1)\right).
\end{equation}
Moreover,
\begin{equation}\label{eq:p-subsets}
 N_p(k)=\frac1q\binom qp+\frac{q-1}{p}.
\end{equation}
\end{lemma}

\begin{proof}
Suppose first that \(1\leq r<p\).
Translation by \(c\in k\) sends an \(r\)-element subset of sum
\(b\) to one of sum \(b+rc\). Since \(r\neq0\) in \(k\),
for any two prescribed sums there is a unique such \(c\).
The numbers of \(r\)-element subsets with the different sums
are therefore equal. As there are \(\binom qr\) subsets and
\(q\) possible sums,
\[
 N_r(k)=\frac1q\binom qr.
\]
A subset counted here either avoids zero or contains zero.
Deleting zero in the latter case gives a zero-sum
\((r-1)\)-element subset of \(k^\times\). Consequently,
\begin{equation}\label{eq:subset-recurrence}
 N_r(k^\times)+N_{r-1}(k^\times)=\frac1q\binom qr.
\end{equation}
Formula~\eqref{eq:nonzero-subsets} holds for \(r=0\), since its
right side is \((1+q-1)/q=1\). If it holds for \(r-1\), then
\eqref{eq:subset-recurrence} and Pascal's identity give
\begin{align*}
 N_r(k^\times)
 &=\frac1q\left(\binom qr-\binom{q-1}{r-1}
                         -(-1)^{r-1}(q-1)\right)\\
 &=\frac1q\left(\binom{q-1}{r}+(-1)^r(q-1)\right).
\end{align*}
Induction proves \eqref{eq:nonzero-subsets} throughout the stated
range.

For \eqref{eq:p-subsets}, count pairs \((S,a)\) such that
\(S\subset k\), \(|S|=p\), \(\sum_{s\in S}s=0\), and
\(a\in S\). There are \(pN_p(k)\) such pairs. The map
\[
 (S,a)\longmapsto\bigl(a,(S-a)\setminus\{0\}\bigr)
\]
is a bijection onto the pairs \((a,T)\) with \(a\in k\),
\(T\subset k^\times\), \(|T|=p-1\), and \(\sum_{t\in T}t=0\).
Indeed, translating all \(p\) elements changes their sum by
\(-pa=0\), and removing zero changes no sum. Conversely,
\((a,T)\) gives \(S=a+(T\cup\{0\})\); this set has \(p\)
elements, contains \(a\), and has sum
\(pa+\sum_{t\in T}t=0\). These two constructions are inverse.
Thus
\[
 pN_p(k)=qN_{p-1}(k^\times)
        =\binom{q-1}{p-1}+q-1,
\]
where \(p-1\) is even. Finally,
\(\binom{q-1}{p-1}/p=\binom qp/q\), which proves
\eqref{eq:p-subsets}.
\end{proof}

We will also use the case \(r=p-2\) of
\eqref{eq:nonzero-subsets}. Since \(p-2\) is odd, it reads
\begin{equation}\label{eq:pminus2-subsets}
 qN_{p-2}(k^\times)=\binom{q-1}{p-2}-(q-1).
\end{equation}

\section{Counting the orbits}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The dimension and faithfulness were proved in
Lemma~\ref{lem:dual}. We first count the orbits on \(V(k)\).
By Lemma~\ref{lem:tuples}, only its two listed coordinate
patterns contribute.

For distinct coordinates, the coordinate set must be a
zero-sum \(p\)-element subset of \(k\). Every such set gives
two \(A_p\)-orbits, so this contribution is
\(2N_p(k)\).

For the second pattern, denote the repeated value by \(a\).
Subtracting \(a\) from the \(p-2\) singly occurring values gives a subset
\(T\subset k^\times\) of size \(p-2\). The sum of all
coordinates is
\[
 2a+\sum_{t\in T}(a+t)=pa+\sum_{t\in T}t
                         =\sum_{t\in T}t.
\]
The multiset belongs to \(V(k)\) exactly when \(T\) has sum
zero. Each choice of \(a\in k\) and such a subset \(T\)
determines one multiset, and the repeated value recovers
\(a\) uniquely. Each multiset gives one \(A_p\)-orbit by
Lemma~\ref{lem:tuples}. This contribution is therefore
\(qN_{p-2}(k^\times)\). Using
\eqref{eq:p-subsets} and \eqref{eq:pminus2-subsets}, we obtain
\begin{align*}
 \#\bigl(V_0(k)/G\bigr)
 &=2N_p(k)+qN_{p-2}(k^\times)\\
 &=\frac2q\binom qp+\frac{2(q-1)}p
               +\binom{q-1}{p-2}-(q-1)\\
 &=\frac2q\binom qp+\binom{q-1}{p-2}
               -\frac{(p-2)(q-1)}p.
\end{align*}
All these stabilizers are trivial.

We next count the orbits on \(V^*(k)=W(k)/L(k)\).
Translation by \(k\) acts freely on ordered tuples:
\(x+c\one=x\) implies \(c=0\).
Thus every class has exactly \(q\) tuple representatives,
namely \(x+c\one\) for \(c\in k\). Translation preserves
both multiplicity patterns of Lemma~\ref{lem:quotient}.

A class with one repeated coordinate value has a unique tuple
representative whose repeated value is zero. Its remaining
values form an arbitrary \((p-2)\)-element subset of
\(k^\times\). An \(A_p\)-permutation of such a normalized
representative still has repeated value zero. If two normalized
representatives differ by a permutation and by a constant
translation, comparison of their repeated values forces that
translation to be zero. Their orbit relation is consequently
exactly the ordinary permutation orbit relation.
Lemma~\ref{lem:tuples} gives one orbit for each subset, and
Lemma~\ref{lem:quotient} gives trivial stabilizers. This
contribution is
\[
 \binom{q-1}{p-2}.
\]

For distinct coordinates, distinguish affine \(\F_p\)-lines
from all other \(p\)-element sets. Write \(\ell\) for the
number of such lines in \(k\). Every one-dimensional
\(\F_p\)-subspace has \(p-1\) nonzero elements, and these
subspaces partition \(k^\times\). There are therefore
\((q-1)/(p-1)\) possible directions. Each direction has
\(q/p\) additive cosets, so
\begin{equation}\label{eq:line-count}
 \ell=\frac{q(q-1)}{p(p-1)}.
\end{equation}
A line is counted once: its direction is the set of differences
of its elements, and then the line is a specified coset of
that direction.

There are \(p!\ell\) ordered tuples with coordinate set a
line. Translation by a constant preserves this property,
so they give \(p!\ell/q\) classes in \(W(k)/L(k)\).
Their stabilizers have order \(p\) by
Lemma~\ref{lem:quotient}, and every orbit therefore has
size \(|A_p|/p=p!/(2p)\). The number of these orbits is
\begin{equation}\label{eq:cyclic-orbits}
 \frac{p!\ell/q}{p!/(2p)}
 =\frac{2p\ell}{q}
 =\frac{2(q-1)}{p-1}.
\end{equation}

The other coordinate sets give
\(p!(\binom qp-\ell)\) tuples and hence
\(p!(\binom qp-\ell)/q\) classes. Their stabilizers are
trivial. Dividing by \(|A_p|=p!/2\), their contribution is
\[
 \frac2q\left(\binom qp-\ell\right).
\]
The two distinct-coordinate contributions add to
\begin{align*}
 \frac{2p\ell}{q}
 +\frac2q\left(\binom qp-\ell\right)
 &=\frac2q\binom qp+\frac{2(p-1)\ell}{q}\\
 &=\frac2q\binom qp+\frac{2(q-1)}p
 =2N_p(k).
\end{align*}
Including the repeated-coordinate contribution gives
\[
 \#\bigl((V^*)_0(k)/G\bigr)
 =\frac2q\binom qp+\binom{q-1}{p-2}
                     +\frac{2(q-1)}p.
\]
Subtracting the formula on \(V\) yields
\[
 \frac{2(q-1)}p+\frac{(p-2)(q-1)}p=q-1.
\]
The stabilizer assertions follow from the two stabilizer
lemmas and \eqref{eq:cyclic-orbits}.
\end{proof}

For a representation \(M\) of \(G\), write
\[
 M_{\fr}(k)=\{m\in M(k):G_m=1\}
\]
for its points with trivial stabilizer.

\begin{corollary}\label{cor:free}
For the representations in Theorem~\ref{thm:main},
\[
 \#\bigl((V^*)_{\fr}(k)/G\bigr)
 -\#\bigl(V_{\fr}(k)/G\bigr)
 =\frac{(q-1)(p-3)}{p-1}.
\]
In particular, over \(\F_p\), \(V\) has \(2\) free orbits and
\(V^*\) has \(p-1\) free orbits.
\end{corollary}

\begin{proof}
Every orbit counted on \(V_0(k)\) is free. On the dual,
the nonfree orbits counted by Theorem~\ref{thm:main} are
exactly the \(2(q-1)/(p-1)\) orbits with cyclic stabilizer
of order \(p\). Therefore the difference of free-orbit
counts is
\[
 (q-1)-\frac{2(q-1)}{p-1}
 =\frac{(q-1)(p-3)}{p-1}.
\]
For \(q=p\), Corollary~\ref{cor:kac} gives the first count
as \(2\), and adding \(p-3\) gives the second as \(p-1\).
\end{proof}

\section{The prime-field examples}\label{sec:prime}

When \(q=p\), a tuple with distinct coordinates has coordinate
set \(\F_p\). Its coordinate sum is zero, since the nonzero
elements occur in pairs \(a,-a\). Its orderings give the two
orbits on \(V_0(\F_p)\).
In the repeated-coordinate case, subtract the repeated value.
The resulting multiset consists of two zeroes and all nonzero
elements of \(\F_p\) except one element \(b\).
Its sum is \(-b\neq0\), so it does not belong to \(V\).
On the dual, the coordinate set \(\F_p\) gives two orbits
with cyclic stabilizer of order \(p\). A normalized repeated-
coordinate multiset consists of two zeroes and \(p-2\)
distinct nonzero values. Choosing its one missing nonzero
value gives \(p-1\) free orbits. Thus the counts \(2\) and
\(p+1\) are also visible directly from the coordinate patterns.

The fixed spaces determine which of these two modules is the
augmentation subspace in the example of
\cite[pp.~325--326]{Isaacs2001}.

\begin{proposition}\label{prop:fixed}
For every \(q\) in Theorem~\ref{thm:main},
\[
 V^{A_p}=L,\qquad (W/L)^{A_p}=0.
\]
Thus the two modules have \(q\) and \(1\) fixed points,
respectively.
\end{proposition}

\begin{proof}
The action of \(A_p\) on the coordinates is transitive.
A fixed tuple consequently has all coordinates equal.
Conversely, every constant tuple belongs to \(V\), because
its coordinate sum is \(pa=0\). This proves \(V^{A_p}=L\).

Suppose that \([x]\in W/L\) is fixed by \(A_p\).
As in \eqref{eq:translation}, its representatives give a
homomorphism
\[
 A_p\longrightarrow(k,+),\qquad\sigma\longmapsto c_\sigma.
\]
For a \(3\)-cycle \(\tau\), its image satisfies
\(3c_\tau=c_{\tau^3}=0\), and \(3\neq0\) in \(k\).
Hence \(c_\tau=0\).
Every even permutation is a product of \(3\)-cycles.
To see this, express it as an even number of transpositions
and group them in pairs. Identical transpositions cancel;
two sharing exactly one letter have product a \(3\)-cycle;
and for four distinct letters, with composition read from
right to left,
\[
 (ab)(cd)=(acb)(acd).
\]
Thus \(c_\sigma=0\) for every \(\sigma\in A_p\).
The tuple \(x\) is itself fixed, so it is constant and
\([x]=0\).
\end{proof}

For example, the formulas of Theorem~\ref{thm:main} and
Corollary~\ref{cor:free} give the following counts.
Each column refers to orbits on rational points.
\[
\begin{array}{cc|rr|rr}
 p&q&\#(V_0(k)/G)&\#((V^*)_0(k)/G)
     &\#(V_{\fr}(k)/G)&\#((V^*)_{\fr}(k)/G)\\ \hline
 5&5 &2&6&2&4\\
 7&7 &2&8&2&6\\
 5&25&6260&6284&6260&6272
\end{array}
\]

\clearpage\endgroup

\clearpage\part{Kac's Conjecture 7}
\begingroup\KacLocalContents{kacseven}
\counterwithout{equation}{section}
\renewcommand{\theHequation}{7.\arabic{equation}}
\let\cite\KacSevenCite
\let\bibitem\KacSevenBibitem
\section{Introduction}

Let $G$ be a linear algebraic group over a field $k$, acting on a
finite-dimensional $k$-vector space $V$, and let
$V^*=\operatorname{Hom}_k(V,k)$ carry the dual action
$(g\lambda)(v)=\lambda(g^{-1}v)$. Kac's seventh conjecture
\cite[\S1.16]{Kac83} compares the orbits in $V$ and $V^*$ according to
the Levi factors of their stabilizers. For each reductive subgroup
$S\subseteq G$, it asserts equality of the orbit numbers and modalities
on the loci where a stabilizer Levi factor is conjugate to $S$. The
characteristic condition in that section is
\begin{equation}\label{eq:characteristic-bound}
 \operatorname{char}k=0\quad\text{or}\quad\operatorname{char}k>\dim V.
\end{equation}
We give three-dimensional counterexamples to the orbit-number assertion
in every characteristic $p>3$, with $G$ smooth, connected and solvable.
We also compute stabilizer-refined rational orbit numbers for dual
alternating-group modules over finite fields.

The comparison of dual orbit sets predates this conjecture.
Pyasetskii proved in 1975 that a representation of a connected complex
linear algebraic group has finitely many orbits if and only if its dual
does, and in that case the two orbit sets are in bijection \cite{Py75}.
The correspondence is described by closures of conormal bundles.
Over a finite field, equality of the whole-space orbit numbers follows
from the orbit-counting formula and equality of the dimensions of the
fixed spaces of an element and its contragredient. Kac records this as
a special case of a result of Brauer, with the statement and proof
communicated by Lusztig \cite[Lemma~2.10]{Kac80}.

In his 1980 work on root systems and quiver representations, Kac called
a point quasifree when its stabilizer contains no nontrivial split
torus \cite[\S2.2]{Kac80}. He proved finite-field orbit duality for
strata specified by maximal split tori of stabilizers
\cite[Lemma~2.11]{Kac80}, and proposed a quasifree-orbit conjecture over
an algebraically closed field of characteristic zero
\cite[p.~81]{Kac80}. Proposition~2.6(b) of that paper proves the
characteristic-zero comparison for a connected reductive Levi type
maximal, with respect to inclusion, among the types that occur.
Dixmier suggested removing this maximality condition
\cite[p.~89]{Kac80}. The resulting assertion is Conjecture~7 in Kac's
Montecatini lectures, delivered in 1982 and published in 1983
\cite[\S1.16]{Kac83}. It follows there as a generalization of
Conjecture~6, which concerns unipotent stabilizers.

Kac also records Weisfeiler's example for the adjoint and coadjoint
representations of $\operatorname{SL}_2$ in characteristic two: the
adjoint representation has infinitely many quasifree orbits and the
coadjoint representation has one \cite[p.~89]{Kac80}. Both modules
have dimension three. Our examples retain dimension three and satisfy
\eqref{eq:characteristic-bound} for every $p>3$. They also give unequal
whole-space orbit numbers and unequal quasifree-orbit numbers for a
solvable group. Thus they contradict the positive-characteristic
assertions of \cite[Proposition~2.6(a),(c)(i)]{Kac80} as printed.
Section~\ref{sec:rational-connected} computes the corresponding rational
orbit numbers and their splitting inside geometric orbits.

Subsequent work gives detailed dual-orbit comparisons for several
classes of representations. B\"urgstein and Hesselink developed
algorithmic classifications for selected Borel actions and their duals
\cite[\S\S3,6]{BH87}. In characteristic zero, Panyushev's
commuting-variety construction yields equality of the modalities of a
representation and its dual \cite[p.~188, Corollary to Theorem~2.3]{Pan94}; he also studied
conormal bundles of stable subvarieties \cite{Pan99}. For Borel actions
on abelian ideals, he described both orbit sets by strongly orthogonal
subsets of roots \cite{Pan17}. Shunin obtained explicit descriptions
of Pyasetskii duality for spherical representations over $\mathbb C$
\cite{Sh26}.

Write $\Ga$ and $\Gm$ for the additive and multiplicative group
schemes. For an integer $m\geq1$, put
$\mu_m=\{t\in\Gm:t^m=1\}$, with its group-scheme structure.
We use classical algebraic stabilizers. Write
\[
 \mathcal G_x=\operatorname{Stab}_G(x),\qquad
 G_x=(\mathcal G_x)_{\mathrm{red}},
\]
where $\mathcal G_x$ is the stabilizer group scheme, and write
$G_x^\circ$ for the identity component of its reduction. Over the
perfect fields used here these reduced groups are smooth.
For a reduced linear algebraic group $H$, let $\Ru(H)$ be its largest
smooth connected normal unipotent subgroup; thus
$\Ru(H)=\Ru(H^\circ)$. A Levi subgroup of $H^\circ$ is a reductive
subgroup $L$ such that $H^\circ=\Ru(H)\rtimes L$.
We also use full Levi factors, for which
\begin{equation}\label{eq:full-levi}
 H=\Ru(H)\rtimes L
\end{equation}
as group schemes; here $L$ may be disconnected. This complement
convention is used in \cite[\S1]{BS18}.
For a $G$-stable set $X$, define
\begin{equation}\label{eq:strata-definition}
 \begin{split}
 X_1&=\{x\in X:G_x^\circ\text{ is unipotent}\},\\
 X_{\mathrm u}&=\{x\in X:G_x\text{ is unipotent}\},\\
 \mathcal L_1(X)&=\{x\in X:G_x=\Ru(G_x)\}.
 \end{split}
\end{equation}
Unipotent groups are closed subgroups of upper unitriangular matrix
groups; they may be disconnected. Thus $X_1$ is the trivial-Levi
stratum for identity components, and $\mathcal L_1(X)$ is the
trivial-Levi stratum for \eqref{eq:full-levi}.
Over a nonclosed field, these conditions refer to the geometric
stabilizer after extension to an algebraic closure. A rational orbit
is an orbit of $G(k)$ on the indicated set of $k$-points.

For a nonempty $G$-stable constructible set $X$ over an algebraically
closed field, put $X_{(i)}=\{x\in X:\dim Gx=i\}$ and define
\[
 \operatorname{mod}(G:X)
 =\max_{i:X_{(i)}\ne\varnothing}(\dim X_{(i)}-i).
\]
If $X$ has finitely many orbits, each nonempty $X_{(i)}$ is a finite
union of $i$-dimensional orbits, so its dimension is $i$ and the
modality is zero.

\begin{theorem}\label{thm:connected}
Let $k$ be algebraically closed of characteristic $p>3$, let $e\geq1$
be an integer, and put $Q=p^e$. On $V=k^3$, define
\begin{equation}\label{eq:matrices}
 N(u)=\begin{pmatrix}1&-u^Q&u\\0&1&0\\0&0&1\end{pmatrix},
 \qquad D(r,s)=s\operatorname{diag}(r,r^{1-Q},1),
\end{equation}
and set
\[
 G=\{g(u,r,s)=N(u)D(r,s):u\in k,\ r,s\in k^\times\}.
\]
Then $G$ is a smooth connected solvable closed subgroup of
$\operatorname{GL}(V)$ of dimension three. Its natural representation
is faithful, and
\begin{align}
 \#(G\backslash V)&=5,&\#(G\backslash V^*)&=6,
     \label{eq:whole-counts}\\
 \#(G\backslash V_1)&=1,&\#(G\backslash(V^*)_1)&=2,
     \label{eq:levi-counts}\\
 \#(G\backslash V_{\mathrm u})&=0,
 &\#(G\backslash(V^*)_{\mathrm u})&=1.
     \label{eq:unipotent-counts}
\end{align}
Moreover, $\mathcal L_1(V)=V_{\mathrm u}$ and
$\mathcal L_1(V^*)=(V^*)_{\mathrm u}$.
\end{theorem}

Taking $S=1$, equation~\eqref{eq:levi-counts} disproves the orbit-number
assertion of Kac's seventh conjecture for Levi factors of stabilizer
identity components. The full-stabilizer convention gives the same
conclusion by \eqref{eq:unipotent-counts}. The two nonempty strata in
\eqref{eq:levi-counts} both have modality zero.

The construction is induced by
$X\mapsto hXF_Q(h)^{-1}$ on upper triangular $2\times2$ matrices,
where $h$ is invertible and upper triangular and $F_Q$ raises each
entry to its $Q$th power. The primal open-orbit stabilizer is the
finite affine group $\AGL_1(\F_Q)$, consisting of the maps
$z\mapsto u+rz$ with $u\in\F_Q$ and $r\in\F_Q^\times$.
The dual open-orbit
stabilizer scheme is $\mu_Q$, and its orbit map is finite and purely
inseparable of degree $Q$. The dual relative invariant defines the
plane curve $X^Q=YZ^{Q-1}$, whose positive-characteristic stabilizer
geometry was studied by Aluffi and Faber \cite[\S2.4]{AF00}.
We compute every orbit and every stabilizer scheme directly.

For the second family let $p\geq5$ be prime, let $f\geq1$ be an
integer, and put $q=p^f$ and $k=\F_q$. Set
\begin{equation}\label{fin:eq:modules}
 W=k^p,\qquad \mathbf1=(1,\ldots,1),\qquad
 E=\left\{x\in W:\sum_{i=1}^p x_i=0\right\}.
\end{equation}
Let $\Gamma=A_p$ be the alternating group on $p$ letters, acting by
$(\sigma x)_i=x_{\sigma^{-1}(i)}$.
The dot product identifies $E^*$ equivariantly with $W/k\mathbf1$.
We regard $\Gamma$ as a constant algebraic group, so that
$\Gamma(k)=A_p$. For $M=E$ or $E^*$, write
\[
 M_{\mathrm{fr}}=\{x\in M(k):\Gamma_x=1\},\qquad
 M_{\mathrm u}=\{x\in M(k):\Gamma_x\text{ is unipotent}\}.
\]
All quotients by $\Gamma$ below are finite sets of rational orbits.
Fractions in the counting formulas are computed in $\mathbb Q$.

\begin{theorem}\label{thm:alternating}
The actions of $\Gamma$ on $E$ and $E^*$ are faithful, both modules
have dimension $p-1$, and all stabilizers are finite \'etale.
Their free-orbit counts are
\begin{align}
 |E_{\mathrm{fr}}/\Gamma|
 &=\frac2q\binom qp+\binom{q-1}{p-2}
       -\frac{(p-2)(q-1)}p,\label{fin:eq:primal-free}\\
 |(E^*)_{\mathrm{fr}}/\Gamma|
 &=\frac2q\binom qp+\binom{q-1}{p-2}
       -\frac{2(q-1)}{p(p-1)}.\label{fin:eq:dual-free}
\end{align}
Moreover, $E_{\mathrm u}=E_{\mathrm{fr}}$ and
\begin{equation}\label{fin:eq:dual-un}
 |(E^*)_{\mathrm u}/\Gamma|
 =\frac2q\binom qp+\binom{q-1}{p-2}+\frac{2(q-1)}p.
\end{equation}
Every nontrivial unipotent stabilizer on $E^*$ is cyclic of order $p$,
and there are $2(q-1)/(p-1)$ orbits with such stabilizers. In particular,
\begin{align}
 |(E^*)_{\mathrm{fr}}/\Gamma|-|E_{\mathrm{fr}}/\Gamma|
 &=\frac{(q-1)(p-3)}{p-1}>0,\label{fin:eq:free-difference}\\
 |(E^*)_{\mathrm u}/\Gamma|-|E_{\mathrm u}/\Gamma|
 &=q-1.\label{fin:eq:un-difference}
\end{align}
\end{theorem}

\begin{corollary}\label{fin:cor:prime}
Over $\F_p$, the modules $E$ and $E^*$ have respectively $2$ and $p-1$
free orbits, and respectively $2$ and $p+1$ orbits with unipotent
stabilizers. They satisfy $p>\dim E$.
\end{corollary}

The pair with $p=q=5$ occurs in Isaacs's study of orbit sizes
\cite[\S1]{Isaacs01}. He considers the sum-zero module and its
character dual. A nontrivial additive character
$\psi:\F_5\to\mathbb C^\times$ identifies the linear and character
duals by $\lambda\mapsto\psi\circ\lambda$: this is an equivariant
injection because a nonzero linear functional is surjective, and both
duals have $5^4$ elements. The two orbit-size distributions printed
there have their module labels interchanged. Our direct calculation
gives two free orbits on the augmentation module and four on its dual;
their respective fixed-point counts, five and one, determine the
assignment (Section~\ref{fin:sec:small}).
Theorem~\ref{thm:alternating} gives the formulas for every prime
$p\geq5$ and every finite extension of $\F_p$.

Gluck \cite{Gluck07} and Fawcett, O'Brien and Saxl \cite{FOS16}
studied regular orbits on deleted permutation modules. The latter's
\S4.3, especially Proposition~4.11, uses coordinate multiplicities and
translations in the fully deleted module, which has dimension $p-2$
when the degree and characteristic both equal $p$. Our two modules have
dimension $p-1$. The needed zero-sum subset formulas are special cases
of Li and Wan's formulas \cite[Theorem~1.2]{LiWan08}; we include their
elementary proofs in Section~\ref{fin:sec:subsets}.

Sections~\ref{sec:group}--\ref{sec:rational-connected} prove
Theorem~\ref{thm:connected}, compute the stabilizer schemes and count
rational orbits of the same group. Sections~\ref{fin:sec:stabilizers}--\ref{fin:sec:small}
prove Theorem~\ref{thm:alternating} by classifying stabilizers and
counting coordinate multisets and their translations.

\section{The group and the representation}\label{sec:group}

Fix $k,p,e,Q$ as in Theorem~\ref{thm:connected}.
The symbols $I$ and $M^t$ denote the identity matrix and the
transpose of a matrix $M$. All matrix identities in this section
hold over every commutative $k$-algebra. The Frobenius identity gives
\[
 N(u)N(v)=N(u+v).
\]
Conjugation by $D(r,s)$ multiplies the $(1,2)$ entry of a matrix
by $r^Q$ and its $(1,3)$ entry by $r$. Consequently
\[
 D(r,s)N(v)D(r,s)^{-1}=N(rv).
\]
Since the diagonal matrices multiply coordinatewise, we obtain
\begin{equation}\label{eq:group-law}
 g(u,r,s)g(v,t,h)=g(u+rv,rt,sh),
\end{equation}
and
\begin{equation}\label{eq:inverse}
 g(u,r,s)^{-1}=g(-r^{-1}u,r^{-1},s^{-1}).
\end{equation}
Thus the parameter group is $(\Ga\rtimes\Gm)\times\Gm$, with
the first multiplicative coordinate acting on the additive
coordinate by ordinary scalar multiplication.

\begin{lemma}\label{lem:closed-group}
The parameterization in \eqref{eq:matrices} is a closed immersion
of group schemes into $\GL_3$. Its image is smooth, connected,
solvable and of dimension three. Its unipotent radical and a Levi
subgroup are
\[
 U=\{N(u):u\in k\},\qquad T=\{D(r,s):r,s\in k^\times\}.
\]
\end{lemma}

\begin{proof}
Consider the closed subgroup of $\GL_3$ consisting of matrices
\[
 M=\begin{pmatrix}a&b&c\\0&d&0\\0&0&f\end{pmatrix}.
\]
Its coordinate ring is $k[a^{\pm1},d^{\pm1},f^{\pm1},b,c]$.
Impose the equations
\begin{equation}\label{eq:closed-equations}
 da^{Q-1}=f^Q,\qquad bf^Q+dc^Q=0.
\end{equation}
Because $a$ and $f$ are units, these equations eliminate $d$ and
$b$ as
\[
 d=f^Qa^{1-Q},\qquad b=-a^{1-Q}c^Q.
\]
The resulting coordinate ring is exactly
$k[a^{\pm1},f^{\pm1},c]$. The regular functions
\[
 s=f,\qquad r=a/f,\qquad u=c/f
\]
recover $M=N(u)D(r,s)$, including over nonreduced
$k$-algebras. They provide the inverse to the parameterization.
Its image is therefore the closed subgroup defined by
\eqref{eq:closed-equations}, and the inclusion is faithful as a
group-scheme representation.

The parameter space $\mathbb A^1\times\Gm^2$ is smooth,
irreducible and three-dimensional. Formula~\eqref{eq:group-law}
shows that $U$ is normal and that $G/U\simeq\Gm^2$. Since
$(N(u)-I)^2=0$, the group $U$ is unipotent. A unipotent upper
triangular matrix has every diagonal entry equal to one. For
$g(u,r,s)$ the last and first diagonal entries then give
$s=r=1$, so every unipotent element of $G$ lies in $U$.
Thus every connected normal unipotent subgroup is contained in
$U$, and $\Ru(G)=U$.
The displayed subgroup $T$ maps isomorphically onto $G/U$.
Both $U$ and $G/U$ are abelian, which also proves solvability.
\end{proof}

To obtain the twisted upper triangular construction, write
\[
 h=\begin{pmatrix}A&B\\0&D\end{pmatrix},\qquad
 X=\begin{pmatrix}y&x\\0&z\end{pmatrix},
 \quad A,D\ne0.
\]
Entrywise $Q$th powers define a group endomorphism $F_Q$.
Multiplication gives
\begin{equation}\label{eq:borel-product}
 hXF_Q(h)^{-1}=
 \begin{pmatrix}
 A^{1-Q}y&AD^{-Q}x-A^{1-Q}B^QD^{-Q}y+BD^{-Q}z\\
 0&D^{1-Q}z
 \end{pmatrix}.
\end{equation}
With coordinate order $(x,y,z)$ and parameters
\[
 u=B/D,\qquad r=A/D,\qquad s=D^{1-Q},
\]
this is the action of $g(u,r,s)$. The identity transformation
forces $B=0$, $A=D$ and $D^{Q-1}=1$, so the kernel is the central
scalar subgroup $\mu_{Q-1}$. Every triple $(u,r,s)$ over $k$ is
obtained: choose $D$ with $D^{1-Q}=s$, and then set $A=rD$ and
$B=uD$. The required root exists because $k$ is algebraically
closed.

\section{Orbit decompositions}

Let $e_1,e_2,e_3$ be the standard column basis of $V=k^3$,
and $e_1^*,e_2^*,e_3^*$ its dual row basis. The action on columns is
\begin{equation}\label{eq:column-action}
 g(u,r,s)\begin{pmatrix}x\\y\\z\end{pmatrix}
 =\begin{pmatrix}s(rx-r^{1-Q}u^Qy+uz)\\sr^{1-Q}y\\sz\end{pmatrix}.
\end{equation}

\begin{proposition}\label{prop:primal-orbits}
The following five locally closed subsets are precisely the
$G$-orbits in $V$.
\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{lll}
\toprule
Representative&Subset&Dimension\\
\midrule
$0$&$x=y=z=0$&$0$\\
$e_1$&$y=z=0,\ x\ne0$&$1$\\
$e_2$&$z=0,\ y\ne0$&$2$\\
$e_3$&$y=0,\ z\ne0$&$2$\\
$(0,1,1)^t$&$yz\ne0$&$3$\\
\bottomrule
\end{tabular}
\end{center}
\end{proposition}

\begin{proof}
The zero and nonzero pattern of $(y,z)$ is preserved by
\eqref{eq:column-action}. If $y=z=0$ and $x\ne0$, the choice
$u=0,r=1,s=x^{-1}$ sends the vector to $e_1$.
For $y\ne0,z=0$, choose $r=1$, $s=y^{-1}$ and $u$ satisfying
$u^Q=x/y$. The image is $e_2$. For $y=0,z\ne0$, take
$r=1$, $s=z^{-1}$ and $u=-x/z$; the image is $e_3$.

Suppose $yz\ne0$. Take $s=z^{-1}$ and choose $r$ with
$r^{Q-1}=y/z$. Then the image is
\[
 (rx/z-u^Q+u,1,1)^t.
\]
Choose a root of $u^Q-u=rx/z$ to obtain $(0,1,1)^t$.
All polynomial equations just used have roots in $k$.
Thus each displayed subset is transitive. They are disjoint and
exhaust $V$. Their dimensions follow from the displayed equations
and nonvanishing conditions: the orbits of $e_2$ and $e_3$ are open
subsets of planes and the last is open in $V$.
\end{proof}

For the dual representation we use rows
$\lambda=(\alpha,\beta,\gamma)$. The usual left action is
$g\lambda=\lambda g^{-1}$. To classify its orbits we can instead
use the right action $\lambda\mapsto\lambda g$, because inversion
permutes $G$. Moreover, over any commutative $k$-algebra,
$\lambda g=\lambda$ is equivalent to $\lambda g^{-1}=\lambda$;
the two actions give the same stabilizer group schemes. The
right-action formula is
\begin{equation}\label{eq:row-action}
 \lambda g(u,r,s)=
 \bigl(sr\alpha,\ sr^{1-Q}(\beta-\alpha u^Q),\ s(\gamma+\alpha u)\bigr).
\end{equation}
Define the polynomial
\begin{equation}\label{eq:delta}
 \Delta(\alpha,\beta,\gamma)=\alpha^{Q-1}\beta+\gamma^Q.
\end{equation}
Substitution into \eqref{eq:row-action} gives
\begin{align}
 \Delta(\lambda g)
 &=s^Q\alpha^{Q-1}(\beta-\alpha u^Q)
      +s^Q(\gamma^Q+\alpha^Qu^Q)\notag\\
 &=s^Q\Delta(\lambda).\label{eq:relative-invariant}
\end{align}
The homogeneous coordinate change
$[X:Y:Z]=[\gamma:-\beta:\alpha]$ sends the projective equation
$\Delta=0$ to $X^Q=YZ^{Q-1}$.

\begin{proposition}\label{prop:dual-orbits}
The following six locally closed subsets are precisely the
$G$-orbits in $V^*$.
\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{lll}
\toprule
Representative&Subset&Dimension\\
\midrule
$0$&$\alpha=\beta=\gamma=0$&$0$\\
$e_2^*$&$\alpha=\gamma=0,\ \beta\ne0$&$1$\\
$e_3^*$&$\alpha=\beta=0,\ \gamma\ne0$&$1$\\
$(0,1,1)$&$\alpha=0,\ \beta\gamma\ne0$&$2$\\
$e_1^*$&$\alpha\ne0,\ \Delta=0$&$2$\\
$(1,1,0)$&$\alpha\Delta\ne0$&$3$\\
\bottomrule
\end{tabular}
\end{center}
\end{proposition}

\begin{proof}
On the invariant plane $\alpha=0$, the subgroup $U$ acts
trivially, and the remaining coordinates transform as
\[
 (\beta,\gamma)\longmapsto(sr^{1-Q}\beta,s\gamma).
\]
The origin and each nonzero coordinate axis are one orbit: take
$r=1$ and scale with $s$. If $\beta\gamma\ne0$, choose
$s=\gamma^{-1}$ and $r^{Q-1}=\beta/\gamma$ to reach
$(\beta,\gamma)=(1,1)$. This proves the first four rows.

For $\alpha\ne0$, choose
$u=-\gamma/\alpha$ and $s=(r\alpha)^{-1}$.
The row in \eqref{eq:row-action} becomes
\begin{equation}\label{eq:dual-normalization}
 \left(1,r^{-Q}\left(\frac{\beta}{\alpha}
                     +\left(\frac{\gamma}{\alpha}\right)^Q\right),0\right).
\end{equation}
The expression in parentheses is $\Delta/\alpha^Q$.
If it vanishes, we obtain $e_1^*$. If it is nonzero, choose
$r$ with $r^Q=\Delta/\alpha^Q$ to obtain $(1,1,0)$.
Equation~\eqref{eq:relative-invariant} distinguishes the two
orbits. They are disjoint from the invariant plane and exhaust
its complement.

The first four dimensions follow from their support conditions.
On $\alpha\ne0$, the equation $\Delta=0$ expresses
$\beta=-\gamma^Q\alpha^{1-Q}$, giving an isomorphism with
$\Gm\times\mathbb A^1$. The last subset is open in $V^*$.
\end{proof}

\section{Stabilizers and Levi strata}

For a left action, $h(gx)=gx$ is equivalent to
$(g^{-1}hg)x=x$ over every commutative $k$-algebra. Hence
$\mathcal G_{gx}=g\mathcal G_xg^{-1}$. Conjugation commutes
with reduction and taking identity components, so stabilizers
at the orbit representatives determine the required strata.
Define three one-dimensional tori in $T$ by
\begin{equation}\label{eq:three-tori}
 T_1=\{D(r,r^{-1})\},\quad
 T_2=\{D(r,r^{Q-1})\},\quad
 T_3=\{D(r,1)\},\qquad r\in k^\times.
\end{equation}
We use $\alpha_Q=\{u\in\Ga:u^Q=0\}$. The finite field $\F_Q$ is
the subfield $\{u\in k:u^Q=u\}$: this set is closed under the
field operations and has $Q$ elements because the polynomial
$u^Q-u$ has degree $Q$ and derivative $-1$.

\begin{proposition}\label{prop:stabilizers}
The stabilizer group schemes and their reductions are given by the
following tables. The displayed equations are equations in the
parameters $(u,r,s)$ of $G$, with $r,s$ invertible.
\begin{center}
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{lll}
\toprule
Point of $V$&Equations for $\mathcal G_x$&$G_x$\\
\midrule
$0$&none&$G$\\
$e_1$&$sr=1$&$U\rtimes T_1$\\
$e_2$&$s=r^{Q-1},\ u^Q=0$&$T_2$\\
$e_3$&$s=1,\ u=0$&$T_3$\\
$(0,1,1)^t$&$s=1,\ r^{Q-1}=1,\ u^Q=u$&$\AGL_1(\F_Q)$\\
\bottomrule
\end{tabular}
\end{center}
\begin{center}
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{lll}
\toprule
Point of $V^*$&Equations for $\mathcal G_\lambda$&$G_\lambda$\\
\midrule
$0$&none&$G$\\
$e_2^*$&$s=r^{Q-1}$&$U\rtimes T_2$\\
$e_3^*$&$s=1$&$U\rtimes T_3$\\
$(0,1,1)$&$s=1,\ r^{Q-1}=1$&$U\rtimes\mu_{Q-1}$\\
$e_1^*$&$sr=1,\ u=0$&$T_1$\\
$(1,1,0)$&$sr=1,\ u=0,\ r^Q=1$&$1$\\
\bottomrule
\end{tabular}
\end{center}
In the second table, $\mu_{Q-1}$ is embedded by $r\mapsto D(r,1)$.
At $e_2$ the stabilizer scheme is $\alpha_Q\rtimes T_2$;
at $(1,1,0)\in V^*$ it is $\mu_Q$. Every other stabilizer in
the tables is smooth.
\end{proposition}

\begin{proof}
The zero vector and zero covector have stabilizer $G$.
For the other primal representatives, \eqref{eq:column-action}
gives
\[
 ge_1=(sr,0,0)^t,\quad
 ge_2=(-sr^{1-Q}u^Q,sr^{1-Q},0)^t,\quad
 ge_3=(su,0,s)^t.
\]
Equality with the original vector gives respectively
$sr=1$; $sr^{1-Q}=1,u^Q=0$; and $s=1,u=0$.
At $(0,1,1)^t$, the last two coordinates force $s=1$ and
$r^{Q-1}=1$. The first then gives $u-u^Q=0$.
These equalities hold over every $k$-algebra, so they give the
full stabilizer schemes.

The equations $u^Q=u$ and $r^{Q-1}=1$ are separable and have
solutions $u\in\F_Q$ and $r\in\F_Q^\times$. Formula
\eqref{eq:group-law} restricts to
\[
 (u,r)(v,t)=(u+rv,rt).
\]
This is the affine group of the line over $\F_Q$, regarded as
a constant finite group of order $Q(Q-1)$.
At $e_2$, the equation $u^Q=0$ instead gives the Frobenius
kernel $\alpha_Q$. Its reduction sets $u=0$, leaving $T_2$.

For the dual basis covectors, \eqref{eq:row-action} gives
\[
 e_2^*g=(0,sr^{1-Q},0),\qquad
 e_3^*g=(0,0,s),\qquad
 e_1^*g=(sr,-sr^{1-Q}u^Q,su).
\]
The first two stabilizers are as listed. In the third, the first
and last coordinates force $sr=1$ and $u=0$, which also satisfy
the middle-coordinate equation. At $(0,1,1)$, the image is
$(0,sr^{1-Q},s)$, so $s=1,r^{Q-1}=1$, with $u$ arbitrary.
At $(1,1,0)$, the image is
\[
 (sr,sr^{1-Q}(1-u^Q),su).
\]
Its first and third coordinates give $sr=1,u=0$; the remaining
equation is $r^{-Q}=1$, equivalently $r^Q=1$.
Thus this stabilizer scheme is $\mu_Q$, embedded by
$r\mapsto g(0,r,r^{-1})$.

The identity $r^Q-1=(r-1)^Q$ shows that its reduction is the
identity group. The other equations describe tori, products or
semidirect products of smooth groups, and the finite separable
subgroups already identified. This proves all reductions and
smoothness assertions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:connected}]
Lemma~\ref{lem:closed-group} gives the properties of the group,
and Propositions~\ref{prop:primal-orbits} and
\ref{prop:dual-orbits} prove \eqref{eq:whole-counts}.
The reduced identity components in the primal stabilizer table
have Levi subgroups, in its displayed order,
\[
 T,\ T_1,\ T_2,\ T_3,\ 1.
\]
In the dual table the corresponding list is
\[
 T,\ T_2,\ T_3,\ 1,\ T_1,\ 1.
\]
For the fourth dual row, the identity component is $U$, since
$\mu_{Q-1}$ is finite and smooth. The finite primal stabilizer
and the trivial reduced dual stabilizer both have trivial
identity component. Consequently
\begin{align*}
 V_1&=\{(x,y,z):yz\ne0\},\\
 (V^*)_1&=\{(\alpha,\beta,\gamma):\alpha=0,\ \beta\gamma\ne0\}
     \ \sqcup\ \{(\alpha,\beta,\gamma):\alpha\Delta\ne0\}.
\end{align*}
The displayed pieces are the orbits already classified, proving
\eqref{eq:levi-counts}.

Every primal reduced stabilizer contains a nonidentity semisimple
matrix. The first four contain a positive-dimensional torus.
For the last, take $r\in\F_Q^\times\setminus\{1\}$; then
\[
 D(r,1)=\diag(r,1,1)
\]
belongs to the stabilizer and is semisimple with an eigenvalue
different from one. Such an $r$ exists since $Q\geq5$.
Thus $V_{\mathrm u}$ is empty. On the dual side, the same
argument excludes every row except the last: the fourth contains
these diagonal elements and all the other excluded rows contain
a torus. The last reduced stabilizer is trivial. Therefore
\[
 (V^*)_{\mathrm u}=\{\alpha\Delta\ne0\},
\]
which proves \eqref{eq:unipotent-counts}.

For a decomposition of an entire reduced stabilizer
$H=\Ru(H)\rtimes L$, the condition $L=1$ implies
$H=\Ru(H)$, a connected unipotent group. All the excluded
stabilizers just exhibited contain a nonidentity semisimple
element. The trivial stabilizer on the dual open orbit has
such a decomposition with $L=1$. This proves the last assertion.
\end{proof}

\section{The inseparable open orbit}

\begin{proposition}\label{prop:inseparability}
For the right action on $V^*$, the orbit map of $(1,1,0)$ is a
finite radicial morphism, purely inseparable of degree $Q$ onto
$O=\{\alpha\Delta\ne0\}$. Its stabilizer group scheme is
$\mu_Q$ and its differential has rank two.
\end{proposition}

\begin{proof}
The orbit map is
\[
 (u,r,s)\longmapsto
 (\alpha,\beta,\gamma)
 =(sr,sr^{1-Q}(1-u^Q),su).
\]
On its image, \eqref{eq:relative-invariant} gives $\Delta=s^Q$.
The coordinate ring of $O$ is
\[
 A=k[\alpha^{\pm1},\gamma,\Delta^{\pm1}],
\]
because $\beta=(\Delta-\gamma^Q)\alpha^{1-Q}$.
There is an isomorphism
\begin{equation}\label{eq:finite-cover-ring}
 k[u,r^{\pm1},s^{\pm1}]
 \simeq A[t]/(t^Q-\Delta)
\end{equation}
over $A$, given by
\[
 t=s,\qquad r=\alpha/t,\qquad u=\gamma/t.
\]
Here $t$ is invertible since $t^Q=\Delta$ is a unit; its inverse
is $t^{Q-1}\Delta^{-1}$. Substituting these formulas in each
direction gives the identity, proving \eqref{eq:finite-cover-ring}.

The monic relation makes the right-hand side free over $A$, with
basis $1,t,\ldots,t^{Q-1}$. It is a domain by the left-hand
side of \eqref{eq:finite-cover-ring}. Localizing at the nonzero
elements of $A$ gives a $Q$-dimensional domain over its fraction
field, hence a field. We obtain a field extension of degree $Q$, generated by
$t$ with $t^{p^e}=\Delta$, so the extension is purely
inseparable. On every geometric fiber, the relation is
$(t-b)^Q=0$ for the unique $Q$th root $b$ of the value of
$\Delta$. The morphism is therefore finite and purely
inseparable of degree $Q$.

The stabilizer calculation is in
Proposition~\ref{prop:stabilizers}. To compute the differential,
write $r=1+\varepsilon a$, $s=1+\varepsilon b$ and
$u=\varepsilon c$, where $\varepsilon^2=0$. Since $Q=0$
in $k$ and $Q\geq2$, the tangent vector of the orbit map is
$(a+b,a+b,c)$. Its image has dimension two. If $\phi$ denotes
the orbit map, then $\phi(hg)=\phi(h)g$. Right translation on
$G$ and right multiplication on $V^*$ are isomorphisms, so the
chain rule transports this rank to every point of $G$.
\end{proof}

The Lie algebra is the tangent space at the identity. The same
differentiation gives
\[
 \Lie(G)=\left\{
 \begin{pmatrix}a+b&0&c\\0&a+b&0\\0&0&b\end{pmatrix}
 :a,b,c\in k\right\}.
\]
The stabilizer tangent space at $e_2$ is given by $a+b=0$
and has dimension two, while the reduced stabilizer $T_2$ has
dimension one. At $(1,1,0)\in V^*$, the equations are
$a+b=c=0$, and the stabilizer tangent space has dimension one
while its reduction has dimension zero. The purely inseparable
degrees $p^e$ are therefore unbounded among faithful
three-dimensional representations, for each fixed prime $p>3$.

\section{Rational orbits of the connected group}\label{sec:rational-connected}

Use the same matrices over $k_0=\F_q$, where $q=p^f$ and $f\geq1$ is an integer,
and regard their orbits over an algebraic closure as the geometric
orbits just classified. Write
\[
 d=\gcd(e,f),\qquad R=p^d.
\]
In this section, a rational orbit means an orbit of the full group
$G(k_0)$ on $V(k_0)$ or $V^*(k_0)$.

\begin{proposition}\label{prop:finite-field}
For all $e,f\geq1$, one has
\begin{align*}
 \#\bigl(G(k_0)\backslash V(k_0)\bigr)
 &=\#\bigl(G(k_0)\backslash V^*(k_0)\bigr)=R+4,\\
 \#\bigl(G(k_0)\backslash V_1(k_0)\bigr)
 &=\#\bigl(G(k_0)\backslash (V^*)_1(k_0)\bigr)=R,\\
 \#\bigl(G(k_0)\backslash V_{\mathrm u}(k_0)\bigr)&=0,
 \qquad
 \#\bigl(G(k_0)\backslash(V^*)_{\mathrm u}(k_0)\bigr)=1.
\end{align*}
Here the subscripts $1$ and $\mathrm u$ are determined by the geometric
reduced stabilizer after extension to an algebraic closure, as in \eqref{eq:strata-definition}.
\end{proposition}

\begin{proof}
The automorphism $\tau:k_0\to k_0$, $a\mapsto a^Q$, has
fixed field $\F_R$. Indeed,
\[
 \gcd(Q-1,q-1)=p^{\gcd(e,f)}-1=R-1,
\]
by the Euclidean algorithm, and the cyclic group $k_0^\times$
has exactly $R-1$ solutions to $a^{Q-1}=1$. It follows also
that the quotient
\[
 k_0^\times/(k_0^\times)^{Q-1}
\]
has $R-1$ elements.

Each of the four non-open primal geometric orbits has a single
$G(k_0)$-orbit of $k_0$-points. The normalizations in the
proof of Proposition~\ref{prop:primal-orbits} use arbitrary
nonzero scalar multiplication and the bijection $u\mapsto u^Q$
of $k_0$, so they work over $k_0$ in the three nonzero cases.

For the open primal locus, first normalize $z=1$. Write the
normalized vector as $(x,a,1)^t$ with $a\ne0$. Any transformation
between two such vectors must have $s=1$. Its action is
\[
 (x,a,1)^t\longmapsto
 (rx+u-r^{1-Q}au^Q,\ r^{1-Q}a,\ 1)^t.
\]
Thus the class of $a$ in
$k_0^\times/(k_0^\times)^{Q-1}$ is invariant.
Within a multiplicative class, a suitable $r$ sends the second
coordinate to any fixed representative $a$. The transformations
preserving it satisfy $r^{Q-1}=1$ and act by
$x\mapsto rx+u-au^Q$. In particular, those with $r=s=1$
act by translations in the image of the additive
map
\[
 L_a:k_0\longrightarrow k_0,\qquad L_a(u)=u-au^Q.
\]
If its kernel has a nonzero element $u$, then
$a=u^{1-Q}$, so $a$ lies in the trivial multiplicative class.
For each of the other $R-2$ classes, $L_a$ is injective and hence
surjective on the finite set $k_0$. That class therefore
contributes exactly one orbit.

For the trivial class, choose $r$ to normalize $a=1$.
Transformations preserving this normalization satisfy
$r^{Q-1}=1$, so $r\in\F_R^\times$, and act by
\[
 x\longmapsto rx+u-u^Q.
\]
The map $1-\tau$ is $\F_R$-linear with kernel $\F_R$.
The domain and codomain have dimension $f/d$ over $\F_R$.
The rank--nullity formula therefore gives
\[
 \dim_{\F_R}\bigl(k_0/(1-\tau)k_0\bigr)
 =\frac fd-\left(\frac fd-1\right)=1.
\]
Multiplication by $\F_R^\times$ has exactly two orbits on that
cokernel, its zero class and its nonzero classes. Thus the primal
open locus contributes $(R-2)+2=R$ rational orbits. The total
is $R+4$.

On the dual plane $\alpha=0$, the origin and the two nonzero
coordinate axes give three rational orbits. On
$\beta\gamma\ne0$, normalize $\gamma=1$; the remaining
coordinate $\beta$ is determined modulo multiplication by a
$(Q-1)$st power. This gives $R-1$ rational orbits.
On $\alpha\ne0$, formula~\eqref{eq:dual-normalization}
works over $k_0$: the nonzero remaining coordinate can be
normalized by the bijection $r\mapsto r^Q$. There are exactly
two rational orbits there, according as $\Delta=0$ or
$\Delta\ne0$. The dual total is therefore
$3+(R-1)+2=R+4$.

The primal stratum $V_1$ is the open locus just counted, giving
$R$ rational orbits. The dual stratum is the disjoint union
of the mixed-coordinate part of $\alpha=0$, giving $R-1$
orbits, and the open dual locus, giving one. Its count is also $R$.
Finally, $V_{\mathrm u}$ is empty and $(V^*)_{\mathrm u}$ is the
dual open locus. Its normalization above works over $k_0$, proving the
last two counts. The same values hold for the full trivial-Levi strata
by Theorem~\ref{thm:connected}.
\end{proof}

\begin{remark}\label{rem:borel-rational-image}
The image of the upper triangular group over $k_0$ in $G(k_0)$
can be read from \eqref{eq:borel-product}. The parameters
$u$ and $r$ are arbitrary, whereas $s=D^{1-Q}$ ranges over
$(k_0^\times)^{Q-1}$. Hence that image has index $R-1$ in
$G(k_0)$. The group in Proposition~\ref{prop:finite-field}
allows all $s\in k_0^\times$.
\end{remark}

For $Q=p$ one has $R=p$ over every finite extension of $\F_p$.
The single primal open geometric orbit splits into $p$ rational orbits;
the two dual geometric orbits in $(V^*)_1$ split into $p-1$ and one.
For this solvable group the maximal torus of a reduced stabilizer is
trivial exactly on the strata with subscript $1$. Thus the geometric
counts $1$ and $2$ give the torus-type counterexample to
\cite[Proposition~2.6(c)(i)]{Kac80}, while the corresponding rational
counts in Proposition~\ref{prop:finite-field} are equal.

The equality of the whole-space rational counts is an instance of the
following orbit-counting identity \cite[Lemma~2.10]{Kac80}.

\begin{proposition}\label{prop:finite-duality}
Let $k_0$ be a finite field. If a finite group $\Gamma$ acts linearly
on a finite-dimensional $k_0$-vector space $M$, then
\[
 |M(k_0)/\Gamma|=|M^*(k_0)/\Gamma|.
\]
\end{proposition}

\begin{proof}
For $g\in\Gamma$, let $A$ be its matrix on $M$ in a chosen basis.
The matrix on the corresponding dual basis is $A^{-t}$.
Since
\[
 A^{-t}-I=A^{-t}(I-A^t),
\]
invariance of rank under transpose and multiplication by an invertible
matrix gives
\[
 \rank(A^{-t}-I)=\rank(A-I).
\]
Write $M^g=\{x\in M:gx=x\}$ for the fixed subspace, and use the same
notation for $M^*$. These two fixed spaces have the same dimension, hence
the same number of $k_0$-points.

Count the pairs $(g,x)\in\Gamma\times M(k_0)$ with $gx=x$.
Summing over $g$ gives $\sum_g |M^g(k_0)|$.
An orbit $O$ contributes $\sum_{x\in O}|\Gamma_x|=|\Gamma|$, since
$|O|\,|\Gamma_x|=|\Gamma|$ for every $x\in O$.
Dividing the two counts by $|\Gamma|$ gives
\[
 |M(k_0)/\Gamma|
 =\frac1{|\Gamma|}\sum_{g\in\Gamma}|M^g(k_0)|
 =\frac1{|\Gamma|}\sum_{g\in\Gamma}|(M^*)^g(k_0)|
 =|M^*(k_0)/\Gamma|.
\]
\end{proof}

\section{Alternating-group modules and stabilizers}\label{fin:sec:stabilizers}

Throughout Sections~\ref{fin:sec:stabilizers}--\ref{fin:sec:small},
let $p\geq5$ be prime, $f\geq1$ an integer, $q=p^f$ and $k=\F_q$, and use
$\Gamma,W,\mathbf1,E$ as in
\eqref{fin:eq:modules}. We identify $E^*$ with the quotient
$W/k\mathbf1$ by the following lemma.

\begin{lemma}\label{fin:lem:duality}
The dot product on $W$ induces a $\Gamma$-equivariant isomorphism $W/k\mathbf1\simeq E^*$.
The actions on $E$ and $E^*$ are faithful, and every stabilizer of a $k$-point
is a constant finite \'etale group.
\end{lemma}

\begin{proof}
Let $e_1,\ldots,e_p$ be the standard basis of $W$. The coordinate-sum
functional takes value $1$ on $e_1$, so its kernel $E$ has dimension $p-1$.
The vector $\mathbf1$ belongs to $E$ because $p=0$ in $k$.
Define
\[
 \phi\colon W\longrightarrow E^*,\qquad
 \phi(y)(v)=\sum_{i=1}^p y_i v_i.
\]
If $y\in\ker\phi$, evaluation on $e_i-e_j\in E$ gives $y_i=y_j$ for all
$i,j$, so $y\in k\mathbf1$. Conversely every element of $k\mathbf1$ annihilates $E$.
Thus $\ker\phi=k\mathbf1$, and the induced map $W/k\mathbf1\to E^*$ is an isomorphism
because both spaces have dimension $p-1$. For $\sigma\in \Gamma$,
\[
 (\sigma\phi(y))(v)=\phi(y)(\sigma^{-1}v)
 =\sum_i y_i v_{\sigma(i)}
 =\sum_j y_{\sigma^{-1}(j)}v_j
 =\phi(\sigma y)(v),
\]
which proves equivariance.

Suppose $\sigma$ acts trivially on $E$. For every $i\ne j$,
\[
 e_{\sigma(i)}-e_{\sigma(j)}=e_i-e_j.
\]
Since $1\ne-1$ in $k$, comparison of the coordinates with coefficients
$1$ and $-1$ gives $\sigma(i)=i$ and $\sigma(j)=j$. Each index occurs in
such a pair, so $\sigma=1$. The dual action is faithful as well: an
invertible matrix with identity inverse transpose is itself the identity.
The constant group $\Gamma$ therefore embeds as a finite reduced subgroup of
each general linear group.

Each component of the constant group scheme $\Gamma$ is $\operatorname{Spec}k$.
For a $k$-point $x$, the stabilizing equations on such a component are
either all satisfied or have no solution. Hence the stabilizer is the
union of the components indexed by permutations fixing $x$. It is
constant and \'etale. Extending the field preserves this same set of
permutations. In the quotient description, this can also be checked
directly: if $\sigma x-x=c\mathbf1$ for a representative $x\in W(k)$ over an
extension field, any coordinate of the equality gives $c\in k$.
\end{proof}

We use two elementary facts about unipotence. If a finite-order matrix
$g$ is unipotent, write $g=I+N$ with $N$ nilpotent. For a sufficiently
large integer $a$,
\[
 g^{p^a}=I+N^{p^a}=I.
\]
Thus its order is a power of $p$. In particular a nonidentity element of
order $2$ or $3$ cannot act unipotently in a faithful representation when
$p\geq5$. Conversely, if $g^p=I$, then $(g-I)^p=0$. A nilpotent matrix has
an upper triangular form with zero diagonal: choose a nonzero kernel
vector and apply induction to the induced nilpotent map on the quotient
by its span. Lifting that quotient basis proves the assertion. In this
basis $g$ and all its powers are upper unitriangular. Hence a cyclic
group of order $p$ is unipotent in the representations under consideration.

\begin{lemma}\label{fin:lem:ordinary}
For $x=(x_1,\ldots,x_p)\in W(k)$, the stabilizer $\Gamma_x$ is unipotent exactly
for the following coordinate patterns:
\begin{enumerate}
\item all $p$ coordinates are distinct;
\item one value occurs twice and $p-2$ other values occur once each.
\end{enumerate}
In both cases $\Gamma_x=1$. A fixed set of $p$ distinct values gives two
$\Gamma$-orbits of ordered tuples. A fixed multiset of the second type gives
one $\Gamma$-orbit.
\end{lemma}

\begin{proof}
For $a\in k$, put $m_a=|\{i:x_i=a\}|$. The permutations fixing $x$ can
permute exactly the positions with equal coordinates. Thus
\[
 \Gamma_x=A_p\cap\prod_{a\in k}S_{m_a},
\]
where $S_{m_a}$ permutes the corresponding set of positions.
If some $m_a\geq3$, a $3$-cycle on three such positions belongs to $\Gamma_x$.
If two distinct values each occur at least twice, exchanging two
positions of each value gives a product of two disjoint transpositions
in $\Gamma_x$. These are nonidentity elements of orders $3$ and $2$,
respectively. The preceding unipotence criterion excludes both cases.

The remaining possibilities are precisely the two stated patterns.
For distinct coordinates the stabilizer in $S_p$ is trivial. For a single
repeated pair it consists of the identity and the transposition of that
pair. The latter is odd, so the intersection with $A_p$ is trivial.
This proves both necessity and sufficiency.

There are $p!$ orderings of a set of distinct values. Each free $A_p$-orbit
has size $|A_p|=p!/2$, so there are two orbits. A multiset with exactly
one repeated pair has $p!/2$ orderings. Its trivial $A_p$-stabilizer makes
these orderings a single orbit. Different multisets are preserved
separately by every coordinate permutation.
\end{proof}

\begin{lemma}\label{fin:lem:quotient}
Let $[x]\in E^*(k)$, represented by $x\in W(k)$. Its stabilizer is unipotent
exactly when $x$ has one of the two patterns in Lemma~\ref{fin:lem:ordinary}.
For a single repeated pair the stabilizer is trivial. For distinct
coordinates, let $S=\{x_1,\ldots,x_p\}$. The stabilizer is trivial unless
\[
 S=a+\F_p c\qquad(a\in k,\ c\in k^\times),
\]
in which case it is cyclic of order $p$.
\end{lemma}

\begin{proof}
The linear quotient $W\to E^*$ is surjective on $k$-points. Its fibers are
$\{x+c\mathbf1:c\in k\}$, so every class has a representative in $W(k)$.
A permutation $\sigma\in \Gamma$ fixes $[x]$ exactly when
\begin{equation}\label{fin:eq:translation}
 \sigma x=x+c_\sigma \mathbf1
\end{equation}
for a unique $c_\sigma\in k$. Since every permutation fixes $\mathbf1$,
\[
 \sigma\tau x
 =\sigma(x+c_\tau \mathbf1)
 =x+(c_\sigma+c_\tau)\mathbf1.
\]
Consequently $\sigma\mapsto c_\sigma$ is a homomorphism
$\Gamma_{[x]}\to(k,+)$ with kernel $\Gamma_x$.
Every coordinate pattern excluded in Lemma~\ref{fin:lem:ordinary} supplies
an element of order $2$ or $3$ in $\Gamma_x\subseteq \Gamma_{[x]}$. Faithfulness on
$E^*$ shows that this element is nonunipotent there too. It remains to
consider the two listed patterns.

Suppose the repeated value is $a$. Equation~\eqref{fin:eq:translation}
preserves the coordinate multiset. Its unique repeated value would
change from $a$ to $a+c_\sigma$, so $c_\sigma=0$. The kernel $\Gamma_x$ is
trivial by Lemma~\ref{fin:lem:ordinary}, giving $\Gamma_{[x]}=1$.

Now suppose the coordinates are distinct. Define
\[
 T_S=\{c\in k:S+c=S\}.
\]
This is an additive subgroup of $k$. It acts freely on $S$, because
$a+c=a$ implies $c=0$. Its orbits therefore have size $|T_S|$, so
$|T_S|$ divides $|S|=p$. If $T_S\ne\{0\}$, choose
$c\in T_S\setminus\{0\}$. The subgroup $\F_p c$ already has $p$ elements,
and hence $T_S=\F_p c$. A free orbit of this group has $p$ elements, so
$S=a+\F_p c$ for any $a\in S$. Conversely, for such a coset, every
translation in $\F_p c$ preserves $S$. Any translation $d$ preserving
$S$ satisfies $a+d\in S$, and therefore $d\in\F_p c$. Thus these cosets
have translation stabilizer exactly $\F_p c$.

The homomorphism in \eqref{fin:eq:translation} is injective because $\Gamma_x=1$.
Its image lies in $T_S$. For each $c\in T_S$, distinctness of the
coordinates gives a unique permutation satisfying
\eqref{fin:eq:translation}. In coordinates, $x_{\sigma^{-1}(i)}=x_i+c$,
so the bijection $i\mapsto x_i$ identifies $\sigma^{-1}$ with translation
by $c$ on $S$. For $c\ne0$ this translation runs through all $p$ values,
and hence both $\sigma^{-1}$ and $\sigma$ are $p$-cycles. The sign of $\sigma$ is
$(-1)^{p-1}=1$, so this permutation belongs to $A_p$. The homomorphism
is therefore onto $T_S$. This identifies $\Gamma_{[x]}$ with either the
trivial group or the cyclic group of order $p$. Both groups are
unipotent by the elementary facts above.
\end{proof}

\section{Zero-sum subsets}\label{fin:sec:subsets}

For $0\leq r<p$, let $M_r$ be the number of $r$-element subsets of
$k^\times$ whose elements sum to zero. Let $N$ be the number of
$p$-element subsets of $k$ whose elements sum to zero. The following
formulas are special cases of \cite[Theorem~1.2]{LiWan08}.

\begin{lemma}\label{fin:lem:subsets}
One has
\begin{align}
 M_r&=\frac{\binom{q-1}{r}+(-1)^r(q-1)}q
       &&(0\leq r<p),\label{fin:eq:Mr}\\
 N&=\frac1q\binom qp+\frac{q-1}p.\label{fin:eq:N}
\end{align}
\end{lemma}

\begin{proof}
The empty subset is the unique subset counted by $M_0$, and
\eqref{fin:eq:Mr} gives $M_0=1$.
Fix $1\leq r<p$. Translation by $c\in k$ adds $rc$ to the sum of the
elements of an $r$-element subset. The scalar $r$ is nonzero in $k$.
For any prescribed sums $a,b\in k$, translation by $(b-a)/r$ therefore
gives a bijection between the subsets with sum $a$ and those with
sum $b$. Among all $\binom qr$ subsets, exactly $\binom qr/q$ have
sum zero. Partitioning these according to whether they contain $0$
gives
\begin{equation}\label{fin:eq:recurrence}
 M_r+M_{r-1}=\frac1q\binom qr.
\end{equation}
Indeed, removing $0$ from a subset containing it leaves a zero-sum
$(r-1)$-element subset of $k^\times$, and adjoining $0$ reverses this
operation. Induction using \eqref{fin:eq:recurrence} and Pascal's identity
now gives
\begin{align*}
 M_r
 &=\frac{\binom qr-\binom{q-1}{r-1}-(-1)^{r-1}(q-1)}q\\
 &=\frac{\binom{q-1}{r}+(-1)^r(q-1)}q.
\end{align*}

To compute $N$, count pairs $(S,a)$ with $S\subset k$, $|S|=p$,
$\sum_{s\in S}s=0$, and $a\in S$. There are $pN$ such pairs.
The map
\[
 (S,a)\longmapsto\bigl(a,(S-a)\setminus\{0\}\bigr)
\]
is a bijection to pairs $(a,T)$ with $a\in k$ and $T\subset k^\times$
a zero-sum $(p-1)$-element subset. To check the sum condition, translation
of $p$ elements by $-a$ changes their sum by $-pa=0$, and deleting $0$
does not change it. The inverse sends
\[
 (a,T)\longmapsto\bigl(a+(\{0\}\cup T),a\bigr).
\]
Its subset has size $p$, contains its marked element $a$, and has sum
$pa+\sum_{t\in T}t=0$. Consequently $pN=qM_{p-1}$. As $p-1$ is even,
\[
 N=\frac{\binom{q-1}{p-1}+q-1}p
   =\frac1q\binom qp+\frac{q-1}p,
\]
where the last equality uses $\binom qp=(q/p)\binom{q-1}{p-1}$.
\end{proof}

In particular, since $p-2$ is odd,
\begin{equation}\label{fin:eq:Mp-2}
 M_{p-2}=\frac{\binom{q-1}{p-2}-(q-1)}q.
\end{equation}

\section{Rational orbits of the alternating group}\label{fin:sec:counts}

\subsection{The augmentation module}
By Lemma~\ref{fin:lem:ordinary}, every unipotent stabilizer in $E$ is
trivial. The distinct-coordinate vectors in $E$ have a zero-sum set
of $p$ coordinate values. Each such set contributes two free orbits,
so their contribution is $2N$.

For the other pattern, denote the repeated value by $a$. After
subtracting $a$ from each coordinate, the multiset consists of two
zeros and a $(p-2)$-element subset $T$ of $k^\times$. Its original
coordinate sum is
\[
 2a+\sum_{t\in T}(a+t)=pa+\sum_{t\in T}t=\sum_{t\in T}t.
\]
Thus the vector lies in $E$ exactly when $T$ has sum zero. The repeated
value and the translated subset are recovered uniquely from the
multiset. There are $q$ choices for $a$ and $M_{p-2}$ choices for $T$.
Each multiset gives one free orbit by Lemma~\ref{fin:lem:ordinary}. Hence
\begin{align}
 |E_{\mathrm{fr}}/\Gamma|=|E_{\mathrm u}/\Gamma|
 &=2N+qM_{p-2}\notag\\
 &=\frac2q\binom qp+\binom{q-1}{p-2}
                  -\frac{(p-2)(q-1)}p.\label{fin:eq:countV}
\end{align}

\subsection{The dual module}
The additive group $(k,+)$ acts on $W(k)$ by $x\mapsto x+c\mathbf1$.
This action is free, commutes with $\Gamma$, and its orbit set is $E^*(k)$.
Each fiber has $q$ elements. Coordinate multiplicities and the property
of forming an affine $\F_p$-line are preserved by these translations.

Let $\ell$ be the number of affine $\F_p$-lines in $k$. A one-dimensional
$\F_p$-subspace has $p-1$ nonzero elements, and distinct such subspaces
partition $k^\times$. There are therefore $(q-1)/(p-1)$ directions.
Each direction has $q/p$ distinct cosets, giving
\begin{equation}\label{fin:eq:lines}
 \ell=\frac{q(q-1)}{p(p-1)}.
\end{equation}

There are $p!\ell$ ordered tuples whose distinct coordinate values form
an affine line. Dividing by the $q$ representatives of each quotient
point gives $p!\ell/q$ points of $E^*(k)$. Their stabilizers have order $p$
by Lemma~\ref{fin:lem:quotient}. Each $\Gamma$-orbit has size $p!/(2p)$, so the
number of these orbits is
\begin{equation}\label{fin:eq:Cpcount}
 \frac{p!\ell/q}{p!/(2p)}
 =\frac{2p\ell}q=\frac{2(q-1)}{p-1}.
\end{equation}
They account for every nontrivial unipotent stabilizer.

The remaining distinct-coordinate sets number $\binom qp-\ell$.
Their ordered tuples give $p!(\binom qp-\ell)/q$ quotient points, all
with trivial stabilizer. Dividing by $p!/2$ gives
\begin{equation}\label{fin:eq:nonlinecount}
 \frac2q\left(\binom qp-\ell\right)
\end{equation}
free orbits. Together, \eqref{fin:eq:Cpcount} and \eqref{fin:eq:nonlinecount}
give the distinct-coordinate contribution
\begin{equation}\label{fin:eq:dual-distinct}
 \frac2q\binom qp+\frac{2(p-1)\ell}q
 =\frac2q\binom qp+\frac{2(q-1)}p=2N.
\end{equation}

For a tuple with a single repeated pair, subtracting its repeated value
gives the unique representative in its translation class whose repeated
value is zero. The remaining values form any $(p-2)$-element subset of
$k^\times$. For a fixed such subset, there are $p!/2$ normalized ordered
tuples. They are distinct quotient points: a translation between two
of them must preserve the repeated value zero, hence is zero. Permuting
coordinates preserves normalization, and their stabilizers are trivial
by Lemma~\ref{fin:lem:quotient}. They consequently form one free $\Gamma$-orbit.
Different subsets give different normalized multisets, hence different
orbits. The contribution is $\binom{q-1}{p-2}$.

Adding this to \eqref{fin:eq:dual-distinct} proves
\[
 |(E^*)_{\mathrm u}/\Gamma|
 =\frac2q\binom qp+\binom{q-1}{p-2}+\frac{2(q-1)}p.
\]
Removing the orbits in \eqref{fin:eq:Cpcount} gives
\begin{align*}
 |(E^*)_{\mathrm{fr}}/\Gamma|
 &=\frac2q\binom qp+\binom{q-1}{p-2}
       +\frac{2(q-1)}p-\frac{2(q-1)}{p-1}\\
 &=\frac2q\binom qp+\binom{q-1}{p-2}
       -\frac{2(q-1)}{p(p-1)}.
\end{align*}
Subtracting \eqref{fin:eq:countV} yields
\begin{align*}
 |(E^*)_{\mathrm u}/\Gamma|-|E_{\mathrm u}/\Gamma|&=q-1,\\
 |(E^*)_{\mathrm{fr}}/\Gamma|-|E_{\mathrm{fr}}/\Gamma|
 &=q-1-\frac{2(q-1)}{p-1}
 =\frac{(q-1)(p-3)}{p-1}.
\end{align*}
The latter is a positive integer: $p\geq5$ and
$q=p^f\equiv1\pmod{p-1}$. Together with Lemma~\ref{fin:lem:duality}, this
completes the proof of Theorem~\ref{thm:alternating}.

\subsection{Prime fields and representatives}
When $q=p$, the only $p$-element subset is $\F_p$ itself, whose sum is
$p(p-1)/2=0$ in $\F_p$. Thus $N=1$. A coordinate multiset with one
repeated value $a$ contains every field element except one value
$b\ne a$, and contains $a$ twice. Its sum is $a-b\ne0$, so no such
tuple lies in $E$. The two free orbits in $E$ are represented by
$(0,1,\ldots,p-1)$ and by the tuple obtained by exchanging its first
two coordinates. Their orderings differ by an odd permutation, so
they represent the two distinct $A_p$-orbits.

In $E^*$, the normalized multisets with a single repeated pair have two
zeros and the values in $\F_p^\times\setminus\{b\}$, where
$b\in\F_p^\times$. Choose any ordering of each such multiset as a
representative. Each multiset gives one free orbit. Thus there are $p-1$
free orbits. The all-distinct classes give two further orbits with
cyclic stabilizer of order $p$, by \eqref{fin:eq:Cpcount}. This proves
Corollary~\ref{fin:cor:prime}, including explicit representatives for every
free orbit.

\section{Levi strata}\label{fin:sec:levi}

For the full trivial-Levi stratum defined in
\eqref{eq:strata-definition}, the finite-group example gives the
following consequence.

\begin{corollary}\label{fin:cor:levi}
For the modules in Theorem~\ref{thm:alternating},
\[
 \mathcal L_1(E)=E_{\mathrm{fr}},\qquad
 \mathcal L_1(E^*)=(E^*)_{\mathrm{fr}},
\]
and
\[
 |\mathcal L_1(E^*)/\Gamma|-|\mathcal L_1(E)/\Gamma|
 =\frac{(q-1)(p-3)}{p-1}>0.
\]
These representations satisfy $\operatorname{char}k>\dim E$.
\end{corollary}

\begin{proof}
By Lemma~\ref{fin:lem:duality}, every stabilizer $H$ is finite and \'etale.
Its identity component is the trivial group, so every connected
subgroup is trivial and $\Ru(H)=1$. A decomposition with $L=1$
therefore says $H=1$. Conversely, $H=1$ has the required trivial
decomposition. This proves the two set equalities. Theorem~\ref{thm:alternating}
gives their orbit-count difference, and $p>p-1=\dim E$ gives the
characteristic inequality.
\end{proof}

For these same stabilizers, $H^\circ=1$ at every point. Hence the stratum
defined by a trivial Levi factor of the identity component is the whole
module, for both $E$ and $E^*$. Their rational orbit counts agree by
Proposition~\ref{prop:finite-duality}.

\begin{proposition}\label{fin:prop:modality}
Over an algebraic closure $\bar k$ of $k$, the free loci in
$E\otimes_k\bar k$ and $E^*\otimes_k\bar k$ both have modality $p-1$.
\end{proposition}

\begin{proof}
Every $\Gamma$-orbit over $\bar k$ is finite and has dimension zero.
Consequently $\operatorname{mod}(\Gamma:X)=\dim X$ for every nonempty
$\Gamma$-stable constructible set $X$.

The free locus of either representation is the complement of the finite
union of fixed subspaces for $g\ne1$. Faithfulness makes each such
subspace proper, so the free locus is open. It is nonempty: the tuples
and quotient classes constructed over $\F_p$ in
Section~\ref{fin:sec:counts} remain free after extension of scalars, by
Lemma~\ref{fin:lem:duality}. Each ambient affine space has dimension
$p-1$, as does its nonempty open free locus. This proves the assertion.
\end{proof}

\section{Small fields}\label{fin:sec:small}

Write $C_p$ for the cyclic group of order $p$. The formulas give the
following values. The column headed $C_p$ counts dual orbits with a
stabilizer isomorphic to $C_p$; the original module
has no such orbits.
\begin{center}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$p$ & $q$ & $|E_{\mathrm{fr}}/\Gamma|$ & $|(E^*)_{\mathrm{fr}}/\Gamma|$
 & $C_p$ & $|(E^*)_{\mathrm u}/\Gamma|$\\
\midrule
5 & 5  & 2    & 4    & 2  & 6\\
7 & 7  & 2    & 6    & 2  & 8\\
5 & 25 & 6260 & 6272 & 12 & 6284\\
\bottomrule
\end{tabular}
\end{center}
For example, at $p=5$ and $q=25$,
\[
\begin{gathered}
 \binom{25}{5}=53130,\qquad \binom{24}{3}=2024,\\[4pt]
 N=\frac{53130+24\cdot5}{25}=2130,\qquad
 M_3=\frac{2024-24}{25}=80.
\end{gathered}
\]
Thus $|E_{\mathrm{fr}}/\Gamma|=2\cdot2130+25\cdot80=6260$,
$|(E^*)_{\mathrm u}/\Gamma|=2\cdot2130+2024=6284$, and removing
$2\cdot24/4=12$ cyclic-stabilizer orbits gives
$|(E^*)_{\mathrm{fr}}/\Gamma|=6272$.

For $M=E$ or $E^*$, write
$M^\Gamma=\{x\in M:gx=x\text{ for every }g\in \Gamma\}$ for the fixed
subspace. The first row recovers Isaacs's example \cite{Isaacs01}.
The assignment of its two modules can also be read from their fixed
points. Every pair of coordinate positions belongs to a $3$-cycle,
so all coordinates of a $\Gamma$-fixed vector in $E$ are equal. Conversely,
constant vectors belong to $E$ and are fixed. Thus $E^\Gamma=k\mathbf1$.
If a class $[x]\in E^*$ is fixed by $\Gamma$, apply \eqref{fin:eq:translation}
to a $3$-cycle. That cycle fixes a coordinate because $p\geq5$;
comparison there gives $c_\sigma=0$. Its three moved coordinates
are therefore equal. Applying this to every triple forces all
coordinates of $x$ to be equal, so $(E^*)^{\Gamma}=0$. For $p=q=5$, the original
module consequently has five fixed points and the dual has one.

\clearpage\endgroup

\clearpage\part{Kac's Conjecture 8}
\begingroup\KacLocalContents{kaceight}
\numberwithin{equation}{section}
\renewcommand{\theHequation}{\theHsection.\arabic{equation}}
\section{Introduction}

Let $G$ be a complex linear algebraic group and let $V$ be a
finite-dimensional rational representation. Its dual representation is
$V^*=\operatorname{Hom}_{\C}(V,\C)$, with
$(g\lambda)(v)=\lambda(g^{-1}v)$. Write $N=\Ru(G)$ for the unipotent
radical, the largest connected normal unipotent subgroup of $G$.
Normality gives actions of $G/N$ on the sets $V/N$ and $V^*/N$ of
$N$-orbits. Conjecture 8 in Kac's 1983 lecture notes
\cite[\S1.16]{Kac83} asserts that these two actions are equivalent.

The comparison of a representation with its dual has a longer history.
Pyasetskii \cite{Pya75} proved that a representation of a connected
complex linear algebraic group has finitely many orbits precisely when
its dual does. In that case, closures of conormal bundles define a
natural correspondence between their orbits. This correspondence
relates orbits through their geometry: the zero orbit on one side is
paired with the open orbit on the other. In \cite[\S2.5]{Kac80},
Kac formulated a duality conjecture for the quasifree loci, consisting
of points whose stabilizers contain no nontrivial split torus.
It compares orbit counts and the maximal dimensions of orbit families.
These questions arose in his study of root systems and quiver
representations.

The conjectures in \cite[\S1.16]{Kac83} successively retain more
information about the group action. Conjecture 6 compares orbit counts
and maximal dimensions of orbit families on the loci with unipotent
stabilizers. Conjecture 7, which Kac attributes to Dixmier, makes the
corresponding comparison after fixing the conjugacy class of a Levi
factor of a point stabilizer. Conjecture 8 retains the action of the
whole quotient group on the orbits of the unipotent radical.

Dual orbit actions have also been studied in finite group theory.
Isaacs \cite[\S1]{Isaacs01} gives a four-dimensional module for the
alternating group $A_5$ over the field with five elements for which the
module and its dual have different distributions of orbit sizes.
More recently, Shunin \cite{Shunin26} describes Pyasetskii duality and
orbit closure diagrams for spherical representations of connected
reductive groups. 
We prove non-equivalence in a form that allows an automorphism of the
acting group. If a group $R$ acts on sets $S$ and $T$, an equivalence
up to automorphism consists of a bijection $F:S\longrightarrow T$
and an abstract group automorphism $\theta:R\longrightarrow R$
satisfying
\begin{equation}\label{eq:equivalence}
 F(A\cdot s)=\theta(A)\cdot F(s)
 \qquad(A\in R,\ s\in S).
\end{equation}
The usual equivariance condition is the case $\theta=\mathrm{id}_R$.
Algebraic groups and their groups of complex points are denoted by
the same letters throughout.

Let $W=\C^3$, with standard basis $e_1,e_2,e_3$ and dual basis
$e_1^*,e_2^*,e_3^*$. Write $E_{ij}=e_i e_j^*$ for the matrix units
and $I$ for the identity matrix. Put
\begin{equation}\label{eq:construction}
 U=\{I+xE_{12}+yE_{13}:x,y\in\C\},\qquad
 R=\GL(W),\qquad G=U\times R,\qquad V=\End(W),
\end{equation}
and define the action by
\begin{equation}\label{eq:representation}
 (u,A)\cdot X=uXA^{-1}.
\end{equation}

\begin{theorem}\label{thm:main}
The group $G$ in \eqref{eq:construction} is connected, the
representation \eqref{eq:representation} is faithful, and
$\Ru(G)=U\times\{I\}$. The induced actions of
$G/\Ru(G)\cong R$ on $V/\Ru(G)$ and $V^*/\Ru(G)$ are
inequivalent up to every abstract automorphism of $R$.
\end{theorem}

Since $\dim V=9$, this gives a nine-dimensional counterexample to
Kac's Conjecture 8. The proof uses the stabilizers of quotient points.
Their elementary abelian $2$-ranks determine the ranks of matrix
representatives. A full-rank stabilizer can then be fixed, and the
rank-one stabilizers containing it yield a contradiction: there are
at least two distinct such stabilizers on one side and only one on the other.

\section{The representation and its quotient actions}

For $u(x,y)=I+xE_{12}+yE_{13}$, the identities
$E_{12}^2=E_{13}^2=E_{12}E_{13}=E_{13}E_{12}=0$ give
\[
 u(x,y)u(x',y')=u(x+x',y+y'),\qquad
 u(x,y)^{-1}=u(-x,-y).
\]
Thus $U$ is a closed subgroup isomorphic to the additive group $\C^2$.
Every element satisfies $(u-I)^2=0$, so $U$ is unipotent.
The group $R=\{A\in\End(W):\det A\ne0\}$ is a nonempty open subset
of the irreducible affine space $\End(W)$, and is therefore
irreducible and connected. The variety $U$ is also irreducible,
being isomorphic to affine space. Hence $G=U\times R$ is connected.

For $(u,A),(u',B)\in G$, the action law follows from
\[
 u\bigl(u'XB^{-1}\bigr)A^{-1}=uu'X(AB)^{-1}.
\]
The entries of $A^{-1}$ are regular functions on $\GL(W)$, so
\eqref{eq:representation} is a rational linear representation.
If $(u,A)$ acts trivially on every matrix $X$, setting $X=I$ gives
$u=A$. It follows that $u$ commutes with every matrix unit.
Commutation with the $E_{ii}$ makes $u$ diagonal, and commutation
with the $E_{ij}$ makes its diagonal entries equal. The only scalar
matrix in $U$ is $I$. Hence the representation is faithful.

To compute the unipotent radical, regard $G$ as the closed subgroup
of $\GL(W\oplus W)$ consisting of block diagonal matrices
$\operatorname{diag}(u,A)$. The subgroup $U\times\{I\}$ is
connected, normal, and unipotent. Let $Q$ be the projection of
$\Ru(G)$ to $R$. Then $Q$ is normal in $R$, and every element of
$Q$ is unipotent, since it is a diagonal block of a unipotent
matrix in $\Ru(G)$.

We show directly that $Q=\{I\}$. If $h\in Q$ is nonidentity,
normality and the Jordan normal form allow us to take
$h=I+E_{12}$ or $h=I+E_{12}+E_{23}$. Put $g=I+E_{21}$.
Since $E_{21}^2=0$, the commutator $c=hgh^{-1}g^{-1}$ satisfies
\[
 c=I+hE_{21}h^{-1}-E_{21}-hE_{21}h^{-1}E_{21}.
\]
Both possible matrices $h$ have $h_{12}=1$ and
$(h^{-1})_{12}=-1$. Since $E_{21}=e_2e_1^*$,
\[
 hE_{21}h^{-1}E_{21}=(h^{-1})_{12}(he_2)e_1^*,\qquad
 \tr\bigl((he_2)e_1^*\bigr)=e_1^*he_2=h_{12}.
\]
Therefore
\[
 \tr(c)=3-\tr(hE_{21}h^{-1}E_{21})
       =3-h_{12}(h^{-1})_{12}=4.
\]
On the other hand, $gh^{-1}g^{-1}\in Q$ by normality, so $c\in Q$.
A unipotent $3\times3$ matrix has trace $3$, a contradiction.
Consequently
\begin{equation}\label{eq:radical}
 N=\Ru(G)=U\times\{I\},\qquad G/N\cong R.
\end{equation}

Identify $V^*$ with $\End(W)$ by the trace pairing
\[
 \langle X,Y\rangle=\tr(XY).
\]
This pairing is nondegenerate: for a nonzero entry $X_{ij}$,
$\tr(XE_{ji})=X_{ij}$. The dual action is
\begin{equation}\label{eq:dual}
 (u,A)\cdot Y=AYu^{-1},
\end{equation}
as is verified by
\[
 \tr\bigl((uXA^{-1})(AYu^{-1})\bigr)
 =\tr(uXYu^{-1})=\tr(XY).
\]

We can therefore write the two orbit sets as
\begin{equation}\label{eq:sets}
 S=U\backslash\End(W),\qquad T=\End(W)/U.
\end{equation}
For $X,Y\in\End(W)$, let $[X]_S=UX$ and $[Y]_T=YU$ denote
their respective orbits. The residual actions are
\begin{equation}\label{eq:actions}
 A\cdot[X]_S=[XA^{-1}]_S,\qquad
 A\cdot[Y]_T=[AY]_T.
\end{equation}
They are well defined because left and right matrix multiplication
commute. Since multiplication by invertible matrices preserves
rank, the rank of a representative defines the rank of a point of
$S$ or $T$.

Write
$H_X=\Stab_R([X]_S)$ and $K_Y=\Stab_R([Y]_T)$.
The stabilizer equations are
\begin{align}
 H_X&=\{A\in R:XA=uX\text{ for some }u\in U\},
 \label{eq:primal-stab}\\
 K_Y&=\{A\in R:AY=Yu\text{ for some }u\in U\}.
 \label{eq:dual-stab}
\end{align}
Indeed, for $v\in U$, $XA^{-1}=vX$ is equivalent to
$XA=v^{-1}X$, and $U$ is closed under inversion.
Equation \eqref{eq:dual-stab} follows
directly from equality of right $U$-orbits.

\section{Rank and point stabilizers}

For an abstract group $H$, define its elementary abelian $2$-rank by
\[
 r_2(H)=\sup\{d\in\Z_{\geq0}:
      (\Z/2\Z)^d\text{ is isomorphic to a subgroup of }H\}.
\]
The value is allowed to be infinite. It is preserved by every
abstract group isomorphism, since such an isomorphism carries
subgroups to isomorphic subgroups.

\begin{lemma}\label{lem:rank}
For all $X,Y\in\End(W)$,
\[
 r_2(H_X)=3-\rank X,\qquad r_2(K_Y)=3-\rank Y.
\]
\end{lemma}

\begin{proof}
Commuting involutions on a complex vector space are
simultaneously diagonalizable. To see this, decompose into the
$1$- and $-1$-eigenspaces of one involution. Each of the other
involutions preserves these eigenspaces; successive decompositions
give a common eigenbasis. Hence an elementary abelian $2$-subgroup
of $\GL_d(\C)$ embeds in the group of diagonal sign matrices and
has rank at most $d$.

First let $E\subset H_X$ be isomorphic to $(\Z/2\Z)^a$, and set
$K=\ker X$. For each $A\in E$, choose $u\in U$ with $XA=uX$.
Write $u=I+P$, where $P^2=0$. Since $A^2=I$,
\[
 X=XA^2=uXA=u^2X=(I+2P)X.
\]
Thus $PX=0$ and $XA=uX=X$. In particular, $A$ preserves $K$
and acts as the identity on $W/K$.

Restriction to $K$ gives a homomorphism $E\longrightarrow\GL(K)$.
If $A$ lies in its kernel, then
\[
 (A-I)W\subset K,\qquad (A-I)K=0,
\]
so $(A-I)^2=0$. As $A^2=I$, we have
\begin{equation}\label{eq:square-zero}
 0=A^2-I=2(A-I)+(A-I)^2=2(A-I),
\end{equation}
which implies $A=I$. The restriction is injective, and the preceding
simultaneous diagonalization argument gives
$a\leq\dim K=3-\rank X$.

Conversely, choose a complement $C$ with $W=K\oplus C$, and
choose a basis of $K$. Independent sign changes on that basis,
extended by the identity on $C$, form a subgroup
$(\Z/2\Z)^{\dim K}$ of $R$. Each such matrix $A$ satisfies
$XA=X$, so it belongs to $H_X$. This proves the first equality.

Now let $E\subset K_Y$ be isomorphic to $(\Z/2\Z)^b$, and put
$J=\operatorname{im}Y$. For $A\in E$, choose $u\in U$ with
$AY=Yu$, and write $u=I+P$ with $P^2=0$. We have
\[
 Y=A^2Y=AYu=Yu^2=Y(I+2P).
\]
Hence $YP=0$ and $AY=Yu=Y$, so $A$ fixes $J$ pointwise.

The action on $W/J$ gives a homomorphism
$E\longrightarrow\GL(W/J)$. If $A$ lies in its kernel, then
$(A-I)W\subset J$ and $(A-I)J=0$. Equation
\eqref{eq:square-zero} again gives $A=I$. Hence
$b\leq\dim(W/J)=3-\rank Y$.
For the reverse inequality, choose a complement $D$ with
$W=J\oplus D$. Independent sign changes on a basis of $D$,
extended by the identity on $J$, fix $Y$ by left multiplication
and therefore belong to $K_Y$. They form
$(\Z/2\Z)^{\dim D}$. This proves the second equality, including
the cases in which $K$ or $D$ has dimension zero.
\end{proof}

For a nonzero covector $\varphi\in W^*$ and a nonzero vector
$v\in W$, define the pointwise stabilizers
\[
 H_{\varphi}=\{A\in R:\varphi A=\varphi\},\qquad
 K_v=\{A\in R:Av=v\}.
\]

\begin{lemma}\label{lem:extreme-ranks}
If $X=w\varphi$ and $Y=v\psi$ have rank one, where
$w,v\in W\setminus\{0\}$ and
$\varphi,\psi\in W^*\setminus\{0\}$, then
\[
 H_X=H_{\varphi},\qquad K_Y=K_v.
\]
If $X$ and $Y$ are invertible, then
\[
 H_X=X^{-1}UX,\qquad K_Y=YUY^{-1}.
\]
\end{lemma}

\begin{proof}
For $A\in H_X$, equation \eqref{eq:primal-stab} becomes
\[
 w(\varphi A)=(uw)\varphi
\]
for some $u\in U$. Equality of the images of these nonzero rank-one
maps gives $uw=cw$ with $c\ne0$. A unipotent matrix has only the
eigenvalue $1$, so $c=1$. The equation then yields
$\varphi A=\varphi$. Conversely, if $\varphi A=\varphi$, then
$XA=X$, which is \eqref{eq:primal-stab} with $u=I$.

For $A\in K_Y$, equation \eqref{eq:dual-stab} gives
\[
 (Av)\psi=v(\psi u)
\]
for some $u\in U$. Equality of the image lines gives $Av=cv$ with
$c\ne0$, and substitution gives $\psi u=c\psi$.
Since $(u-I)^2=0$, it follows that
$(c-1)^2\psi=\psi(u-I)^2=0$. Thus $c=1$ and $Av=v$.
Conversely, $Av=v$ implies $AY=Y$, so $A\in K_Y$.

For invertible $X$, equation $XA=uX$ is equivalent to
$A=X^{-1}uX$, and every $u\in U$ gives such a stabilizer element.
Likewise, for invertible $Y$, equation $AY=Yu$ is equivalent to
$A=YuY^{-1}$. These are the asserted full-rank stabilizers.
\end{proof}

\section{Proof of Theorem \ref{thm:main}}

The assertions about connectedness, faithfulness, and the unipotent
radical were proved in Section 2. Suppose that a bijection $F:S\longrightarrow T$
and an abstract automorphism $\theta:R\longrightarrow R$ satisfy
\eqref{eq:equivalence}.
For every $s\in S$, equivariance implies
\begin{equation}\label{eq:transport}
 \theta\bigl(\Stab_R(s)\bigr)=\Stab_R(F(s)).
\end{equation}
If $A$ fixes $s$, then $\theta(A)$ fixes $F(s)$.
Conversely, if $B$ fixes $F(s)$, write $B=\theta(A)$ using
surjectivity of $\theta$. Then $F(A\cdot s)=F(s)$, and injectivity
of $F$ gives $A\cdot s=s$. This proves equality.

If $F([X]_S)=[Y]_T$, Lemma \ref{lem:rank} and
\eqref{eq:transport} give
\[
 3-\rank X=r_2(H_X)=r_2(K_Y)=3-\rank Y.
\]
Thus $F$ preserves rank. In particular,
$F([I]_S)=[Y_0]_T$ for an invertible matrix $Y_0$.
Lemma \ref{lem:extreme-ranks} gives
\[
 \theta(U)=Y_0UY_0^{-1}.
\]
Define
\[
 F'(s)=Y_0^{-1}\cdot F(s),\qquad
 \theta'(A)=Y_0^{-1}\theta(A)Y_0.
\]
The map $F'$ is a bijection, $\theta'$ is an abstract automorphism,
and
\[
 F'(A\cdot s)
 =Y_0^{-1}\cdot\bigl(\theta(A)\cdot F(s)\bigr)
 =\theta'(A)\cdot F'(s),
\]
and $\theta'(U)=U$. Left multiplication by $Y_0^{-1}$ preserves
rank, so $F'$ also preserves rank. Replacing the pair $(F,\theta)$ by
$(F',\theta')$, we may assume
\begin{equation}\label{eq:normalization}
 \theta(U)=U.
\end{equation}

The rank-one points $[E_{12}]_S$ and $[E_{13}]_S$ have stabilizers
$H_{e_2^*}$ and $H_{e_3^*}$, respectively. Every element of $U$
fixes both covectors, so
\[
 U\subset H_{e_2^*},\qquad U\subset H_{e_3^*}.
\]
These two subgroups are distinct: the matrix
$\operatorname{diag}(1,1,2)$ belongs to $H_{e_2^*}$ and does not
belong to $H_{e_3^*}$.

Rank preservation and Lemma \ref{lem:extreme-ranks} show that
their images under $\theta$ are $K_{v_2}$ and $K_{v_3}$ for some
nonzero vectors $v_2,v_3\in W$. By \eqref{eq:normalization},
both subgroups contain $U$, so both vectors are fixed by $U$.
Directly,
\[
 (I+xE_{12}+yE_{13})
 (a e_1+b e_2+c e_3)
 =(a+xb+yc)e_1+b e_2+c e_3.
\]
This equals $a e_1+b e_2+c e_3$ for all $x,y\in\C$ precisely
when $b=c=0$. Hence
\[
 W^U:=\{w\in W:uw=w\text{ for every }u\in U\}=\C e_1.
\]
Both $v_2$ and $v_3$ are therefore nonzero multiples of $e_1$.
Fixing a nonzero multiple of $e_1$ is equivalent to fixing $e_1$,
so
\[
 \theta(H_{e_2^*})=K_{v_2}=K_{e_1}
 =K_{v_3}=\theta(H_{e_3^*}).
\]
Applying $\theta^{-1}$ contradicts
$H_{e_2^*}\ne H_{e_3^*}$. This proves the theorem.\qed

\endgroup

\noindent
Zhili College, Tsinghua University, Beijing 100084, China\par
\noindent\href{mailto:tangqy24@mails.tsinghua.edu.cn}
  {\texttt{tangqy24@mails.tsinghua.edu.cn}}

\end{document}